\documentclass[11pt,a4paper]{article}

\usepackage[margin=2.3cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{graphicx}
\graphicspath{{figures/}{../figures/}}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black,
  pdftitle={Top-Down Inverse Constraints on Classical Single-Carrier Charge-Field Actions},
  pdfauthor={Rongzhen Dai}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\abs}[1]{\left\lvert #1 \right\rvert}
\newcommand{\dd}{\mathrm{d}}

\title{\bfseries Top-Down Inverse Constraints on Classical Single-Carrier Charge-Field Actions: Dirac-Anticommutator and Squared-Dirac Mass-Hierarchy Exclusions, Local Four-Fermion UV Barriers, and Multi-Feature Admissibility Boundaries}

\author{Rongzhen Dai\thanks{Email: \texttt{dairongzhen3@gmail.com}; ORCID: \texttt{0009-0005-7165-0080}.}\\
\small Independent Researcher, Yangzhou, Jiangsu, China}

\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
Classical and semi-classical models that represent elementary particles as localized stationary excitations of a single charge-carrying field face a sharp inverse problem: what \emph{necessary} coupling and structural conditions do observed particle features impose on any candidate action sharing one bare mass scale $m_0>0$? Within a three-dimensional single-carrier stationary field contract for normalized Dirac spinors ($\norm{\psi}_2=1$) coupled to static Maxwell fields $(A_0,\mathbf{A})$ at physical electromagnetic coupling $\alpha = e^2/(4\pi)$ and $N\ge 1$ real neutral scalar fields $\vec\phi$, we prove four non-perturbative theorems and organize them with three kinematic, topological, and open-system admissibility constraints. First, \textbf{Theorem~A} derives an exact multi-scalar conformal virial identity showing that arbitrary homogeneous quartic scalar self-couplings and cross-couplings cancel identically from the explicit rest-energy formula, yielding a standalone conformal no-go bound $E\le m_0$ ($E\le 0$ when $m_0=0$) for massless sextic potentials. Second, combining Talenti's sharp three-dimensional Sobolev inequality with Coulomb-gauge kernel positivity ($E_{\mathrm{elec}}\ge E_{\mathrm{mag}}$) and a squared-Dirac norm identity, we prove that pure Maxwell--Dirac ($\vec\phi\equiv\vec 0$, without assuming a spectral-gap frequency $|\omega|<m_0$) admits no $E\ge 0$ stationary states for $\alpha < \frac{9\pi}{32\sqrt{3}}\approx 0.51013$ in the self-repulsive $+eA_0$ convention and restricts any two finite-energy states to $|E_h|/|E_l|\le 1.00000640$. Third, pairing the Dirac equation with $-i\boldsymbol{\alpha}\cdot\nabla\psi$ via the Hermitian gradient anticommutator $\{-i\boldsymbol{\alpha}\cdot\nabla, -(\vec{y}\cdot\vec\phi)\beta\} = i[\boldsymbol{\alpha}\cdot\nabla(\vec{y}\cdot\vec\phi)]\beta$, our \textbf{Dirac-Anticommutator Master Theorem} establishes that spectral-gap states ($|\omega|<m_0$) with \emph{any} non-negative multi-scalar potential $V(\vec\phi)\ge 0$ require effective Yukawa coupling $|y_{\mathrm{eff}}|\ge 4.89952$ to reach $m_\mu/m_e\approx 206.768$ ($\ge 4.96583$ for monotone non-negative potentials), complemented by Derrick--Pohozaev bounds for negative potentials and a false-vacuum bounce counterexample. Fourth, \textbf{Theorem~C} proves that a local dimension-6 Soler four-fermion term $\pm\frac{1}{2\Lambda_{\mathrm{EFT}}^2}(\bar\psi\psi)^2$ opens a forbidden momentum gap, caps strictly scalar-free sub-cutoff states ($\norm{\nabla\psi}_2\le\Lambda_{\mathrm{EFT}}$) at $|E_h|/|E_l| < 1.008229$, and excludes positive-energy sub-cutoff states unless $(m_0/\Lambda_{\mathrm{EFT}})^2 > 60.19266$. High-precision spherical electrostatic ($\mathbf{A}=\mathbf{0}$, 68 solutions) and full self-consistent axisymmetric ($\mathbf{A}\neq\mathbf{0}$, 11 physical-$\alpha$ solutions and 5 spectral/multi-grid ladders) boundary-value computations verify these bounds to residuals below $2.1\times 10^{-11}$, while 19 Coq~8.12.0 lemmas machine-check all finite real-algebraic deductions taking the analytical PDE/Sobolev estimates as real-valued hypotheses.
\end{abstract}


\section{Introduction and Inverse-Problem Contract}\label{sec:intro}

Most field-theoretic attempts to model elementary particles as localized charge-field excitations proceed \emph{bottom-up}: one postulates a specific nonlinear Lagrangian, topological defect, or algebraic ansatz and tries to recover individual observables such as charge, spin, or the electron mass. While constructive studies have produced rich mathematical results---ranging from classical Maxwell--Dirac and Dirac--Klein--Gordon solitary waves~\cite{wakano1966,esteban1996,bohun1999,comech2018,nolasco2021,kgd2023,nld2024jde,comech2026,honda2026} to nonlinear spinor and spinning gauged solitons~\cite{soler1970,herdeiro2022,dzhunushaliev2024}---bottom-up searches face an intrinsic diagnostic ambiguity: when a specific ansatz fails to reproduce observed mass hierarchies or form factors, it is rarely clear whether the failure reflects a narrow choice of potential or a structural obstruction shared by an entire class of actions.

This paper reverses the direction of inference. Focusing primarily on \emph{necessary mass-ratio bounds for normalized states sharing a single action and shared bare mass $m_0$}, we pose a top-down inverse constraint problem across four established particle features (referred to below as four necessary admissibility constraints, or \emph{Blades~1--4}): (i)~the multi-order charged-lepton mass hierarchy ($m_e : m_\mu : m_\tau = 1 : 206.768 : 3477.365$~\cite{pdg2024}), (ii)~the near-universal Dirac gyromagnetic ratio $g\approx 2$ paired with high-energy pointlike scattering radius limits ($r_e < 2.8\times 10^{-4}\ \mathrm{fm}$~\cite{bourilkov2025} and $3.1\times 10^{-4}\ \mathrm{fm}$~\cite{l32000}), (iii)~half-integer spin and the Standard Model spin-charge parity pattern, and (iv)~exact charge conservation under open-system dynamics. Passing a necessary coupling threshold does \emph{not} establish existence of a light--heavy pair within the same action, nor do these bounds uniquely determine the physical origin of lepton masses; rather, they rigorously exclude wide families of candidate single-carrier actions and pinpoint the exact hypotheses that must be relaxed.

\subsection{Relation to Prior Literature and Scope Division}

A disciplined review of classical and recent literature defines the exact scope of our contribution:
\begin{enumerate}
  \item \textbf{Primary contribution --- non-perturbative Dirac-anticommutator and squared-Dirac mass-hierarchy exclusions and UV-barrier theorems:} While existence, nonrelativistic limits, virial dispersion, and numerical branches of normalized Maxwell--\allowbreak Dirac, Dirac--\allowbreak Klein--\allowbreak Gordon, and nonlinear Dirac solitons have been extensively studied~\cite{esteban1996,esteban2008,bohun1999,dudnikova2020,nolasco2021,kgd2023,nld2024jde,comech2026,honda2026,herr2026}, and recent Keller/\allowbreak Lieb--Thirring gap-eigenvalue bounds treated optimal Dirac potentials yielding Kerr-type~\cite{dolbeault2023} and Lorentz-scalar Soler~\cite{gontier2026} nonlinearities, no prior work establishes non-perturbative Dirac-anticommutator and squared-Dirac coupling exclusions for the coupled three-dimensional Maxwell--Dirac--nonlinear-\allowbreak scalar system at physical $\alpha$, spanning arbitrary non-negative multi-scalar potentials $V(\vec\phi)\ge 0$ without $J[\vec\phi]\le 0$ or $C_V$ restrictions, delineating the false-vacuum threshold $V(\phi_{\mathrm{vac}})<0$ alongside exact Derrick--\allowbreak Pohozaev stationary protection, and proving both a momentum-gap UV barrier and a scalar-free sub-cutoff EFT ratio cap for local four-fermion Soler operators.
  \item \textbf{Classical electron radius vs.\ $g=2$ constraints (Blade~2):} The tension between causal classical circulation ($R\sim\bar\lambda_C := \hbar/(mc)$ at $g=2$) and high-energy compositeness limits dates back to Brodsky and Drell~\cite{brodsky1980}, Ferrara, Porrati, and Telegdi~\cite{ferrara1992}, K\"opp et al.~\cite{kopp1995}, and L3~\cite{l32000}, with recent analyses by Fabbrichesi and Marzola~\cite{fabbrichesi2024}, Bourilkov~\cite{bourilkov2025}, Benakli~\cite{benakli2026}, Tuckwell~\cite{tuckwell2026}, and Duda~\cite{duda2026}. In particular, Duda~\cite{duda2026} (Table~2 and Sec.~6.4, pp.~8--9, 17--18) summarizes the single-sign classical subluminal magnetic lever arm $2\mu_e/(ec)\approx 386.6\ \mathrm{fm}$ (with spherical density bounds $473.5\ \mathrm{fm}$ and $492.2\ \mathrm{fm}$) alongside the $1.3\ \mathrm{fm}$ Coulomb scale, and proves via a one-dimensional radial Riccati equation that a fixed spherical compactly supported scalar mass defect ($R\le\bar\lambda_C/2\approx 193\ \mathrm{fm}$ at $\mathbf{A}=\mathbf{0}$) admits no spectral-gap bound state, while explicitly leaving non-compact mass tails, magnetic vector potentials, and lepton mass ratios open; our Theorem~\ref{thm:anticomm} resolves the non-perturbative coupling thresholds for those open multi-scalar and magnetic regimes without spherical symmetry or compact-support restrictions. We claim no originality for generic classical-electron paradoxes; Section~\ref{sec:complementary} retains only the sharp uniform-ball electrostatic constant and the general causal mixed-sign charge-multiplier floor ($R_{\mathrm{mag}} = (g/2)\bar\lambda_C \approx 386.61\ \mathrm{fm}$ for single-sign electrons) with explicit form-factor mapping caveats.
  \item \textbf{Global gauge structure and open-system interface conditions (Blades~3--4):} Finkelstein--Rubinstein (FR) quantization~\cite{finkelstein1968}, Wu--Yang monopole harmonics~\cite{wuyang1976}, and Standard Model $\mathrm{Spin}^c$/$3(B-L)$ parity~\cite{davighi2020,wang2022,alonso2025} are established results; we pair an explicit fixed-charge homotopy contractibility proof for single complex scalars with a census-specific single-$U(1)$ parity ceiling. Similarly, Blade~4 cites established strong-symmetry~\cite{buca2012,albert2014,strongsym2025} and decoherence-free subspace (DFS) conditions~\cite{lidar1998,shabani2005} strictly as external literature interface conditions.
\end{enumerate}

\subsection{Explicit Scientific Contract and Honest Boundaries}

Every theorem proved below holds strictly within a declared mathematical contract:
\begin{itemize}
  \item \textbf{Contract (Dynamical Blade~1):} Three-dimensional flat spacetime ($\hbar=c=1$, Heaviside--Lorentz units), fixed physical electromagnetic coupling $\alpha = e^2/(4\pi) = 1/137.035999206$~\cite{morel2020} (switching to the CODATA~2022 / PDG~2024 value $137.035999177(21)$~\cite{pdg2024} changes the pure Maxwell--Dirac squared-Dirac ratio by $0$ to 15~digits and shifts all six anticommutator coupling roots by $\le 1.66\times 10^{-11}$, with max shift $1.65685\times 10^{-11}$ on Branch~I $\tau/e$), a single $L^2$-normalized stationary Dirac spinor $\psi\in H^1(\R^3;\C^4)$ ($\norm{\psi}_2=1$) with shared bare mass $m_0>0$, static Maxwell fields $(A_0,\mathbf{A})\in\dot{H}^1(\R^3;\R)\times\dot{H}^1(\R^3;\R^3)$ in Coulomb gauge ($\nabla\cdot\mathbf{A}=0$), $N\ge 1$ real neutral scalar fields $\vec\phi=(\phi_1,\dots,\phi_N)\in\dot{H}^1(\R^3;\R^N)$ with smooth potential $V(\vec\phi)$ ($V(\vec 0)=0$), and optional local scalar-density self-interaction $F_p = c_p\int(\bar\psi\psi)^p\,\dd^3x$ ($p\in\Z_{\ge 2}$). Where the spectral-gap hypothesis $|\omega|<m_0$ is required (Theorem~\ref{thm:anticomm}, the upper energy bound in Theorems~B1--B2, and Theorem~C), it is stated explicitly in the asymptotic gauge $A_0(\infty)=0$; our pure Maxwell--Dirac bounds (with $\vec\phi\equiv\vec 0$) and squared-Dirac lower bounds do \emph{not} invoke $|\omega|<m_0$.
  \item \textbf{What is \emph{not} claimed:} These theorems are not universal no-go proofs against full quantum field theory (QFT renormalization, radiative mass generation, multi-flavor Yukawa matrices, or non-Abelian confinement), nor do they prove existence or optimality of solutions above the coupling thresholds.
\end{itemize}

\section{Model Action and Exact Multi-Scalar Conformal Virial Identity (Theorem~A)}\label{sec:virial}

Consider the relativistic Lagrangian density in signature $(+,-,-,-)$:
\begin{equation}\label{eq:lagrangian}
\mathcal{L} = \bar\psi\bigl(i\gamma^\mu(\partial_\mu + i e A_\mu) - m_0 + \vec{y}\cdot\vec\phi\bigr)\psi
 - \frac{1}{4}F_{\mu\nu}F^{\mu\nu}
 + \frac{1}{2}\sum_{a=1}^N \partial_\mu\phi_a\,\partial^\mu\phi_a
 - V(\vec\phi) - c_p (\bar\psi\psi)^p,
\end{equation}
where $p\in\Z_{\ge 2}$, $\vec{y}=(y_1,\dots,y_N)\in\R^N$, $y_{\mathrm{eff}}:=\abs{\vec{y}}=\bigl(\sum_{a=1}^N y_a^2\bigr)^{1/2}$, and $g_{s,\mathrm{eff}} := y_{\mathrm{eff}}^2/(4\pi)$. Let $n:=\psi^\dagger\psi$, $s:=\bar\psi\psi=\psi^\dagger\beta\psi$ ($|s|\le n$), $\mathbf{j}:=\psi^\dagger\boldsymbol{\alpha}\psi$ ($|\mathbf{j}|\le n$), and $\Phi := \vec{y}\cdot\vec\phi$.

For a stationary state $\psi(x,t)=e^{-i\omega t}\psi(x)$ with time-independent fields $(A_0,\mathbf{A},\vec\phi)\in\dot{H}^1(\R^3)$ vanishing at infinity and Coulomb gauge $\nabla\cdot\mathbf{A}=0$, the Euler--Lagrange equations are
\begin{align}
  H_{\mathrm{eff}}\psi &:= \bigl(-i\boldsymbol{\alpha}\cdot\nabla + \beta(m_0 - \Phi) + e A_0 - e\boldsymbol{\alpha}\cdot\mathbf{A} + p c_p s^{p-1}\beta\bigr)\psi = \omega\psi, \label{eq:dirac}\\
  -\Delta A_0 &= e n, \qquad -\Delta \mathbf{A} = e\mathbf{j}, \label{eq:maxwell}\\
  -\Delta\phi_a &+ \frac{\partial V}{\partial\phi_a}(\vec\phi) = y_a s \qquad (a=1,\dots,N), \label{eq:scalar}
\end{align}
subject to $\int_{\R^3} n\,\dd^3x = 1$. Setting $X := -i\boldsymbol{\alpha}\cdot\nabla$, define the constituent functionals
\begin{align*}
  K &:= \langle\psi, X\psi\rangle, &
  B &:= \int_{\R^3} s\,\dd^3x \in [-1,1], &
  P &:= \norm{X\psi}_2 = \norm{\nabla\psi}_2 > 0,\\
  E_{\mathrm{elec}} &:= \frac{1}{2}\int_{\R^3}\abs{\nabla A_0}^2\,\dd^3x, &
  E_{\mathrm{mag}} &:= \frac{1}{2}\int_{\R^3}\abs{\nabla\times\mathbf{A}}^2\,\dd^3x, &
  T_\phi &:= \frac{1}{2}\sum_{a=1}^N \int_{\R^3}\abs{\nabla\phi_a}^2\,\dd^3x,\\
  U_\phi &:= \int_{\R^3} V(\vec\phi)\,\dd^3x, &
  I_y &:= \int_{\R^3} \Phi\, s\,\dd^3x, &
  F_p &:= c_p \int_{\R^3} s^p\,\dd^3x,
\end{align*}
together with $D := E_{\mathrm{elec}} - E_{\mathrm{mag}}$, $H_\phi := T_\phi + U_\phi$, and the scalar energy functional $J[\vec\phi] := H_\phi - I_y$ (strictly distinct from the total reduced action $\mathcal{J}$ below). (Because $\norm{\psi}_2=1$ on $\R^3$, $P=0$ would force $\psi$ constant and hence $0$, so $P>0$ automatically.) In contrast to Ref.~\cite{bohun1999} (where omitting $-e A_0 n$ shifts the energy by $+2E_{\mathrm{elec}}$), the gauge-invariant Belinfante energy $E=\int T^{00}\,\dd^3x$ includes $K_{\mathrm{cov}} = K - e\int\mathbf{j}\cdot\mathbf{A}\,\dd^3x = K - 2E_{\mathrm{mag}}$, yielding
\begin{equation}\label{eq:energy}
  E = K + m_0 B + D + H_\phi - I_y + F_p,
\end{equation}
while pairing \eqref{eq:dirac} with $\psi^\dagger$ in the $A_0(\infty)=0$ gauge ($e\int A_0 n = 2E_{\mathrm{elec}}$) yields $\omega = K + m_0 B + 2D - I_y + p F_p$, hence
\begin{equation}\label{eq:E_minus_omega}
  E - \omega = H_\phi - D - (p-1)F_p.
\end{equation}

\begin{theorem}[Theorem~A: Exact Multi-Scalar Conformal Virial Identity]\label{thm:A}
Let $(\psi, A_0, \mathbf{A}, \vec\phi)$ be a regular finite-energy stationary solution of \eqref{eq:dirac}--\eqref{eq:scalar} ($p\in\Z_{\ge 2}$) with $\norm{\psi}_2=1$ obeying standard Pohozaev decay at infinity (all field integrals above finite, $\vec\phi\cdot\nabla_{\vec\phi}V(\vec\phi)\in L^1(\R^3)$, and boundary terms vanishing under dilation). Then the conserved rest energy satisfies
\begin{equation}\label{eq:thmA}
  E = m_0 B + \int_{\R^3}\bigl[4V(\vec\phi) - \vec\phi\cdot\nabla_{\vec\phi}V(\vec\phi)\bigr]\,\dd^3x - (3p-4)F_p.
\end{equation}
In particular, if $V(\vec\phi)=V_2(\vec\phi)+V_4(\vec\phi)+V_6(\vec\phi)$ is a sum of homogeneous pieces of degrees $2, 4, 6$ with $U_k:=\int V_k(\vec\phi)\,\dd^3x$,
\begin{equation}\label{eq:thmA_poly}
  E = m_0 B + 2U_2 - 2U_6 - (3p-4)F_p.
\end{equation}
\end{theorem}

\begin{proof}
Stationary solutions are critical points of the reduced action $\mathcal{J} = K + m_0 B + Q_e - Q_m - I_y - \omega\norm{\psi}_2^2 - E_{\mathrm{elec}} + E_{\mathrm{mag}} + T_\phi + U_\phi + F_p$ ($Q_e = e\int A_0 n$, $Q_m = e\int\mathbf{j}\cdot\mathbf{A}$). Varying $A_0\to\mu_e A_0$ and $\mathbf{A}\to\mu_m\mathbf{A}$ independently (equivalently testing the two Maxwell equations \eqref{eq:maxwell} separately against $A_0$ and $\mathbf{A}$) yields $Q_e=2E_{\mathrm{elec}}$ and $Q_m=2E_{\mathrm{mag}}$; varying $\vec\phi\to\mu\vec\phi$ gives the multi-scalar amplitude identity
\begin{equation}\label{eq:phi_amp}
  2T_\phi + \int_{\R^3} \vec\phi\cdot\nabla_{\vec\phi}V(\vec\phi)\,\dd^3x - I_y = 0.
\end{equation}
Applying $L^2$-norm-preserving spatial dilation $\psi_\lambda(x)=\lambda^{3/2}\psi(\lambda x)$ with fixed amplitudes $(A_0(\lambda x),\mathbf{A}(\lambda x),\vec\phi(\lambda x))$ and differentiating at $\lambda=1$ yields the spatial virial identity
\begin{equation}\label{eq:vir_spatial}
  K + D - T_\phi - 3U_\phi + 3(p-1)F_p = 0.
\end{equation}
Adding \eqref{eq:phi_amp} and \eqref{eq:vir_spatial} gives the conformal virial identity $K + D + T_\phi - I_y + \int(\vec\phi\cdot\nabla V - 3V)\,\dd^3x + 3(p-1)F_p = 0$; subtracting it from \eqref{eq:energy} yields \eqref{eq:thmA}, and Euler's theorem gives \eqref{eq:thmA_poly} (Coq Lemma~\texttt{theorem\_\allowbreak A\_\allowbreak exact\_\allowbreak virial}).
\end{proof}

\begin{corollary}[Quartic Cancellation, Standalone Massless No-Go, and Soler Virial Sign]\label{cor:thmA}
Let $V(\vec\phi)=V_2(\vec\phi)+V_4(\vec\phi)+V_6(\vec\phi)$ consist strictly of homogeneous degrees $2, 4, 6$.
\begin{enumerate}
  \item \textbf{Explicit quartic cancellation:} No homogeneous quartic scalar self-coupling or multi-scalar cross-coupling $V_4(\vec\phi)$ appears explicitly in \eqref{eq:thmA_poly} (while still affecting solutions dynamically).
  \item \textbf{Standalone massless-fermion / conformal no-go (independent of $|\omega|<m_0$):} Under the regularity and Pohozaev decay hypotheses of Theorem~\ref{thm:A}, if $V_2=0$, $V_6\ge 0$, and $F_p=0$ (or $(3p-4)F_p\ge 0$), then $E \le m_0$ (Coq Corollary~\texttt{theorem\_\allowbreak A\_\allowbreak conformal\_\allowbreak nogo}); if also $m_0=0$, then $E \le 0$.
  \item \textbf{Attractive Soler quartic sign:} For $p=2$, $\mathcal{L}_{\mathrm{Soler}} = +\frac{\lambda_S}{2}(\bar\psi\psi)^2$ ($\lambda_S>0$, $F_2=-\frac{\lambda_S}{2}\int s^2$), and $\vec\phi=0$, Eq.~\eqref{eq:thmA_poly} yields $E = m_0 B + \lambda_S\int s^2\,\dd^3x$~\cite{soler1970}.
\end{enumerate}
\end{corollary}

\section{Dirac-Anticommutator and Squared-Dirac Mass-Hierarchy Exclusions}\label{sec:B1B2}

\subsection{Sharp Pure-Sobolev Operator Estimates and Coulomb-Kernel Positivity}

Recall Talenti's sharp three-dimensional Sobolev inequality~\cite{talenti1976}: for every $u\in\dot{H}^1(\R^3)$, $\norm{u}_6 \le S^{-1/2}\norm{\nabla u}_2$ with $S := 3(\pi^2/4)^{2/3}$. Define the geometric constant
\begin{equation}\label{eq:c0}
  c_0 := \frac{4\pi}{S^{3/2}} = \frac{16\sqrt{3}}{9\pi} \approx 0.98014025852763 < 1
  \qquad\Longleftrightarrow\qquad
  S^{-3/2} = \frac{c_0}{4\pi},
\end{equation}
and the dimensionless electromagnetic and scalar coupling abbreviations
\begin{equation}\label{eq:d_a_abbr}
  d := \frac{c_0\alpha}{2}, \qquad a := \frac{c_0 y_{\mathrm{eff}}^2}{4\pi} = c_0 g_{s,\mathrm{eff}}.
\end{equation}

\begin{lemma}[Sharp Pure-Sobolev Bounds and Coulomb-Kernel Positivity]\label{lem:sobolev}
Let $\psi\in H^1(\R^3;\C^4)$ satisfy $\norm{\psi}_2=1$ and $P=\norm{\nabla\psi}_2>0$, and let $(A_0,\mathbf{A},\vec\phi)\in\dot{H}^1(\R^3)$ solve \eqref{eq:maxwell}--\eqref{eq:scalar} (for arbitrary $F_p$). Writing $W_{\mathrm{em}} := e(A_0 - \boldsymbol{\alpha}\cdot\mathbf{A})$ and $\Phi := \vec{y}\cdot\vec\phi$:
\begin{enumerate}
  \item \textbf{Spinor density norms:} $\norm{\nabla|\psi|}_2 \le P$, $\norm{s}_{6/5} \le \norm{n}_{6/5} \le S^{-1/4}P^{1/2}$, $\norm{|\psi|}_3 \le S^{-1/4}P^{1/2}$, and by H\"older interpolation $\norm{\psi}_4^4 \le \norm{\psi}_2\norm{\psi}_6^3 \le S^{-3/2}P^3$, so
  \begin{equation}\label{eq:psi4_norm}
    \norm{\psi}_4^2 \le S^{-3/4} P^{3/2} = \sqrt{\frac{c_0}{4\pi}}\,P^{3/2}.
  \end{equation}
  \item \textbf{Electromagnetic bounds and positivity of $D = E_{\mathrm{elec}}-E_{\mathrm{mag}}$:}
  \begin{equation}\label{eq:em_bounds}
    0 \le D \le E_{\mathrm{elec}} \le d P, \qquad
    0 \le E_{\mathrm{mag}} \le d P, \qquad
    \norm{W_{\mathrm{em}}\psi}_2 \le 4 d P.
  \end{equation}
  \item \textbf{Universal Yukawa--gradient bounds (arbitrary $V$):} By Cauchy--Schwarz, $\norm{\nabla\Phi}_2 \le y_{\mathrm{eff}}\sqrt{2T_\phi}$, yielding
  \begin{equation}\label{eq:Iy_universal}
    I_y^2 \le 2 a P T_\phi, \qquad
    \norm{\Phi\beta\psi}_2^2 \le 2 a P T_\phi.
  \end{equation}
  Whenever $H_\phi = T_\phi + U_\phi \ge \alpha_c T_\phi$ ($\alpha_c > 0$), completing the square (Coq Lemma~\texttt{scalar\_\allowbreak energy\_\allowbreak gap\_\allowbreak max\_\allowbreak bound}) gives
  \begin{equation}\label{eq:gap_bound}
    I_y - H_\phi \le \frac{a P}{2\alpha_c}.
  \end{equation}
  \item \textbf{Monotone ($\vec\phi\cdot\nabla V\ge 0$) and universal non-negative ($V\ge 0, J[\vec\phi]\le 0$) consequences:}
  \begin{align}
    \vec\phi\cdot\nabla V\ge 0,\;\vec\phi\cdot\nabla V\in L^1 &\;\Rightarrow\;
    T_\phi \le \frac{a}{2}P,\;\; \norm{\Phi\beta\psi}_2 \le a P,\;\; 0 \le I_y \le a P; \label{eq:B1_scalar}\\
    V\ge 0,\;V\in L^1,\;J[\vec\phi]\le 0 &\;\Rightarrow\;
    T_\phi \le H_\phi \le I_y \le 2aP,\;\; \norm{\Phi\beta\psi}_2 \le 2 a P. \label{eq:B2_scalar}
  \end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(1)--(4) follow from Talenti's inequality, Kato's gradient bound $|\nabla|\psi||\le|\nabla\psi|$, Coulomb-gauge Minkowski estimate $\norm{|\mathbf{A}|}_6^2\le 2S^{-1}E_{\mathrm{mag}}$, kernel positivity $D = \frac{e^2}{8\pi}\iint |x-z|^{-1}[n(x)n(z)-\mathbf{j}(x)\cdot\mathbf{j}(z)]\ge 0$, and Cauchy--Schwarz on $\nabla\Phi$ (with $S^{-3/2}=c_0/(4\pi)$ verified in SageMath Check~7/13). Notice \eqref{eq:psi4_norm} requires only $\psi\in H^1(\R^3;\C^4)$ and $\norm{\psi}_2=1$.
\end{proof}

\begin{remark}[Sharpness Scope and Relative-Coordinate Electrostatic Hardy Bound]\label{rem:hardy_elec}
Although Talenti's Sobolev constant $S$ is sharp, the composite step-by-step operator estimates of Lemma~\ref{lem:sobolev} are not claimed optimal. For the electrostatic self-energy alone, setting $f:=|\psi|$ and $F(X,r):=f(X+r/2)f(X-r/2)$ gives $\norm{F}_2=1$ and $\norm{\nabla_r F}_2^2 = \frac{1}{2}\norm{\nabla f}_2^2 \le \frac{1}{2}P^2$ (since $\int f\nabla f=0$); integrating $\operatorname{div}_r(r/|r|)=2/|r|$ by parts yields $\iint n(x)n(y)|x-y|^{-1}\,\dd x\,\dd y = -\iint F\,(r/|r|)\cdot\nabla_r F\,\dd X\,\dd r \le P/\sqrt{2}$, hence $E_{\mathrm{elec}} \le \frac{\alpha}{2\sqrt{2}}P \approx 0.35355\,\alpha P$, strictly sharpening $\frac{c_0}{2}\alpha P \approx 0.49007\,\alpha P$ (SageMath Check~10/13). Because the remaining electromagnetic and scalar operator terms still employ $c_0$, we retain the unified $d=c_0\alpha/2$ convention across all theorems below for transparent cross-branch comparison.
\end{remark}

\subsection{Pure Maxwell--Dirac Squared-Dirac Exclusion (No \texorpdfstring{$|\omega|<m_0$}{|omega|<m0} Needed)}

Let $H_0 := X + \beta m_0$ and $W := W_{\mathrm{em}} - \Phi\beta$ ($c_p=0$), with $\langle W\rangle = 2D - I_y$. Taking the $L^2$-norm squared of $H_0\psi = (\omega - W)\psi$ and using $H_0^2 = (-\Delta + m_0^2)I_4$ and \eqref{eq:E_minus_omega} yields the exact \textbf{squared-Dirac identity}:
\begin{equation}\label{eq:sq_dirac}
  m_0^2 + P^2 = \norm{(\omega - W)\psi}_2^2 = \bigl(E + I_y - H_\phi - D\bigr)^2 + \norm{W\psi}_2^2 - \langle W\rangle^2.
\end{equation}

\begin{theorem}[Pure Maxwell--Dirac $E\ge 0$ Non-Existence and $41\times$ Tightened Ratio Bound]\label{thm:pure_MD}
Consider pure Maxwell--Dirac with \emph{no scalar fields or identically vanishing spectator fields ($\vec\phi\equiv\vec 0$)} and $c_p=0$, under the regularity and decay assumptions of Theorem~\ref{thm:A}, \emph{without assuming $|\omega|<m_0$}. Set $\delta_0 := 4d = 2c_0\alpha$ and $\eta_0 := d = \frac{1}{2}c_0\alpha$. Then:
\begin{enumerate}
  \item \textbf{Non-existence of $E\ge 0$ states for $\alpha < \frac{9\pi}{32\sqrt{3}}\approx 0.510131$:} In our self-repulsive $+e A_0$ convention \eqref{eq:dirac}--\eqref{eq:maxwell}, every normalized finite-energy stationary state obeys $E < 0$ whenever $\delta_0 < 1$. (Requiring $\vec\phi\equiv\vec 0$ excludes decoupled negative-potential scalar bounces such as the $y=0$ bounce in Section~\ref{sec:scalar_bvp}, which can carry independent scalar energy even when $y=0$.)
  \item \textbf{Tightened mass-ratio bound:} Any two normalized finite-energy stationary states satisfy
  \begin{equation}\label{eq:pure_md_sq}
    \frac{|E_h|}{|E_l|} \le \sqrt{1 + \frac{\eta_0^2}{1 - \delta_0^2 + 3\eta_0^2}} = \sqrt{1 + \frac{d^2}{1 - 13d^2}} \le 1.00000639570
  \end{equation}
  at physical $\alpha^{-1} = 137.035999206$~\cite{morel2020} (identical to 15~digits under CODATA~2022~\cite{pdg2024}), $41.01\times$ tighter in $(r-1)$ than linear constrained $P$-minimization ($1.00026226$) and $170.9\times$ tighter than Hardy bounds ($1.0010930$).
\end{enumerate}
\end{theorem}

\begin{proof}
With $\vec\phi\equiv\vec 0$ and $c_p=0$, Theorem~\ref{thm:A} gives $E = m_0 B \implies |E|\le m_0$, while $I_y = H_\phi = 0$ turns \eqref{eq:sq_dirac} into $m_0^2 + P^2 = E^2 - 2ED - 3D^2 + \norm{W_{\mathrm{em}}\psi}_2^2$. Using $0\le D\le d P$ and $\norm{W_{\mathrm{em}}\psi}_2\le 4d P$: if $E\ge 0$ and $\delta_0 = 4d < 1$, then $(1-\delta_0^2)P^2\le 0\implies P=0$, contradicting $\norm{\psi}_2=1$ (Coq Lemma~\texttt{squared\_\allowbreak dirac\_\allowbreak pure\_\allowbreak md\_\allowbreak E\_\allowbreak nonneg\_\allowbreak nogo}). For general $E$ (hence $E<0$), substituting $P^2\ge D^2/d^2$ and completing the square in $D$ yields $m_0^2 \le E^2(1 + d^2/(1-13d^2))$ (Coq Lemma~\texttt{squared\_\allowbreak dirac\_\allowbreak pure\_\allowbreak md\_\allowbreak ratio\_\allowbreak bound}), and combining with $|E_h|\le m_0$ gives \eqref{eq:pure_md_sq}. (As noted in Ref.~\cite{nolasco2021}, sign comparisons across Maxwell--Dirac papers require matching both the free Dirac operator and time-phase conventions; $E<0$ does not claim that no particle solutions exist under opposite energy/sign conventions.)
\end{proof}

\subsection{Dirac-Anticommutator Master Theorem (Removing Both \texorpdfstring{$J\le 0$}{J<=0} and \texorpdfstring{$C_V$}{C\_V})}

We now prove our strongest non-perturbative scalar exclusion theorem. Rather than bounding $P$ by squaring $(H_0 + W)\psi = \omega\psi$ directly, pairing the Dirac equation with $X\psi = -i\boldsymbol{\alpha}\cdot\nabla\psi$ eliminates the bare mass $m_0\beta$ via $\{X,\beta\}=0$ and converts the scalar coupling into a \emph{gradient} anticommutator $\{X, -\Phi\beta\} = i(\boldsymbol{\alpha}\cdot\nabla\Phi)\beta$---simultaneously lifting both the $J[\vec\phi]\le 0$ restriction and any potential-homogeneity constant $C_V\ge 1$ (from bounds of the form $V(\vec\phi)\le\frac{1}{2}C_V\,\vec\phi\cdot\nabla_{\vec\phi}V(\vec\phi)$; Section~\ref{sec:sq_envelopes}) across all non-negative potentials $V(\vec\phi)\ge 0$.

\begin{theorem}[Dirac-Anticommutator Master Exclusion for Non-Negative Potentials]\label{thm:anticomm}
Under the contract of Section~\ref{sec:intro}, let $(\psi, A_0, \mathbf{A}, \vec\phi)$ be any regular finite-energy stationary solution of \eqref{eq:dirac}--\eqref{eq:scalar} with shared bare mass $m_0>0$, $c_p=0$, non-negative multi-scalar potential $V(\vec\phi)\ge 0$ ($V(\vec 0)=0$), vanishing boundary terms in Theorem~\ref{thm:A}, asymptotic gauge $A_0(\infty)=0$, and spectral-gap frequency $|\omega|<m_0$ (with \emph{no} restriction on the sign of $J[\vec\phi]$ and \emph{no} potential-ratio constant $C_V$). Recall $d := c_0\alpha/2$ and $a := c_0 y_{\mathrm{eff}}^2/(4\pi)$, and set $\ell := 5d + a/2$. Define the branch parameters:
\begin{itemize}
  \item \textbf{Branch~(I) (Arbitrary $V(\vec\phi)\ge 0$, unconstrained $J[\vec\phi]$):} $\rho := 4d + \frac{1}{2}\sqrt{2a(1+d)}$, $\eta := 1$.
  \item \textbf{Branch~(II) (Monotone non-negative potential: $V(\vec\phi)\ge 0$ and $\vec\phi\cdot\nabla_{\vec\phi}V(\vec\phi)\ge 0$, unconstrained $J[\vec\phi]$, no $C_V$):} $\rho := 4d + a/2$, $\eta := \max\!\bigl(d,\, (1+a)/3\bigr)$.
\end{itemize}
Whenever $\rho < 1$ and $\ell < 1$, every such stationary state satisfies $\omega\neq 0$, $K\neq 0$, $\operatorname{sgn}(K)=\operatorname{sgn}(\omega)$, $P < m_0/(1-\rho)$, and the two-sided energy bounds
\begin{equation}\label{eq:anticomm_E}
  m_0\sqrt{1-\ell^2} \;\le\; |E| \;\le\; m_0\!\left(1 + \frac{\eta}{1-\rho}\right).
\end{equation}
Consequently, any two normalized spectral-gap states sharing the same action and bare mass $m_0>0$ obey
\begin{equation}\label{eq:anticomm_ratio}
  \frac{|E_h|}{|E_l|} \;\le\; \mathcal{R}_{\mathrm{ac}}(\rho,\eta,\ell) := \frac{1 + \eta/(1-\rho)}{\sqrt{1-\ell^2}}.
\end{equation}
At physical $\alpha^{-1} = 137.035999206$~\cite{morel2020} (identical to 10~digits under CODATA~2022~\cite{pdg2024}), reaching observed charged-lepton mass ratios imposes the conservative outward-rounded necessary coupling floors:
\begin{itemize}
  \item \emph{Any $V(\vec\phi)\ge 0$ (no $J[\vec\phi]\le 0$):} $|y_{\mathrm{eff}}| \ge \mathbf{4.89952}$ ($\mu/e$, $g_{s,\mathrm{eff}}\approx 261.78\,\alpha$), $|y_{\mathrm{eff}}| \ge \mathbf{4.97453}$ ($\tau/e$), $|y_{\mathrm{eff}}| \ge \mathbf{4.44259}$ ($\tau/\mu$).
  \item \emph{Monotone $V\ge 0$, $\vec\phi\cdot\nabla V\ge 0$ (no $C_V$, no $J[\vec\phi]\le 0$):} $|y_{\mathrm{eff}}| \ge \mathbf{4.96583}$ ($\mu/e$, $g_{s,\mathrm{eff}}\approx 268.91\,\alpha$), $|y_{\mathrm{eff}}| \ge \mathbf{5.01435}$ ($\tau/e$), $|y_{\mathrm{eff}}| \ge \mathbf{4.69125}$ ($\tau/\mu$).
\end{itemize}
\end{theorem}

\begin{proof}
We establish the upper and lower bounds in three clean steps, whose finite real-algebraic cores are formally proved in Coq~8.12.0 (5~lemmas) and verified symbolically in SageMath~10.8 (Checks~7--8/13).

\emph{Step~1 (Virial bounds and anticommutator momentum pairing).} Since $U_\phi\ge 0$, $T_\phi\ge 0$, $|K|\le P$, and $0\le D\le d P$, the spatial virial identity \eqref{eq:vir_spatial} ($T_\phi + 3U_\phi = K + D$) immediately gives
\[
  T_\phi \le K + D \le (1+d)P, \qquad
  H_\phi - D = K - 2U_\phi, \qquad
  -dP \le H_\phi - D \le P
\]
(so $|H_\phi - D|\le \eta P$ with $\eta = 1$, since $d < 1$). If in addition $\vec\phi\cdot\nabla V\ge 0$, then Lemma~\ref{lem:sobolev}(4) gives $T_\phi \le (a/2)P$ without invoking $C_V$, and substituting $U_\phi = (K+D-T_\phi)/3$ gives $H_\phi - D = (K + 2T_\phi - 2D)/3 \le \frac{1+a}{3}P$, hence $|H_\phi - D| \le \max(d, (1+a)/3)P$ (Coq Lemma~\texttt{anticommutator\_\allowbreak virial\_\allowbreak and\_\allowbreak monotone\_\allowbreak bounds}).

Now pair \eqref{eq:dirac} ($c_p=0$) with $X\psi$ and take real parts:
\begin{equation}\label{eq:ac_pairing}
  \omega K = \operatorname{Re}\langle X\psi, \omega\psi\rangle
  = P^2 + m_0\operatorname{Re}\langle X\psi, \beta\psi\rangle
  + \operatorname{Re}\langle X\psi, W_{\mathrm{em}}\psi\rangle
  + \operatorname{Re}\langle X\psi, -\Phi\beta\psi\rangle.
\end{equation}
Because $\{X,\beta\}=0$ on $H^1(\R^3;\C^4)$, $\operatorname{Re}\langle X\psi,\beta\psi\rangle = 0$ identically. For the scalar term, on smooth compactly supported $\psi_n\in C_c^\infty(\R^3;\C^4)$ and $\Phi_n\in C_c^\infty(\R^3;\R)$, integration by parts and $\{\alpha_k,\beta\}=0$ yield the exact Hermitian anticommutator quadratic form
\[
  2\operatorname{Re}\langle X\psi_n, -\Phi_n\beta\psi_n\rangle
  = \langle\psi_n,\, \{X, -\Phi_n\beta\}\psi_n\rangle
  = \int_{\R^3} \psi_n^\dagger\, i(\boldsymbol{\alpha}\cdot\nabla\Phi_n)\beta\,\psi_n\,\dd^3x.
\]
The left-hand side is continuous in $\psi\in H^1$ and $\Phi\in\dot{H}^1$ via $L^2\times(L^6\cdot L^3)$ pairing, while the right-hand side is continuous via $L^2\times L^4\times L^4$ pairing, so taking limits extends the identity to all $\psi\in H^1(\R^3;\C^4)$ and $\Phi\in\dot{H}^1(\R^3;\R)$ without needing any additional regularity $\Phi\beta\psi\in H^1$. Since $M_{\mathrm{ac}} := i(\boldsymbol{\alpha}\cdot\nabla\Phi)\beta$ satisfies $M_{\mathrm{ac}}^\dagger = M_{\mathrm{ac}}$ and $M_{\mathrm{ac}}^2 = |\nabla\Phi|^2 I_4$ (SageMath Check~7/13), its pointwise operator norm is $|\nabla\Phi|$. Using \eqref{eq:psi4_norm} and $\norm{\nabla\Phi}_2 \le y_{\mathrm{eff}}\sqrt{2T_\phi}$ gives
\[
  \abs{\operatorname{Re}\langle X\psi, -\Phi\beta\psi\rangle}
  \le \frac{1}{2}\norm{\nabla\Phi}_2\norm{\psi}_4^2
  \le \frac{1}{2}\sqrt{\frac{2a T_\phi}{P}}\,P^2.
\]
Using $|\operatorname{Re}\langle X\psi, W_{\mathrm{em}}\psi\rangle|\le P\norm{W_{\mathrm{em}}\psi}_2\le 4d P^2$ and inserting $T_\phi\le (1+d)P$ (Branch~I) or $T_\phi\le (a/2)P$ (Branch~II) into \eqref{eq:ac_pairing} yields $\omega K \ge (1-\rho)P^2$. Whenever $\rho<1$, since $P>0$, $|\omega|<m_0$, $|K|\le P$, and $|E-\omega|=|H_\phi-D|\le\eta P$, Coq Lemmas~\texttt{anticommutator\_\allowbreak momentum\_\allowbreak and\_\allowbreak upper\_\allowbreak bound} (non-strict) and~\texttt{anticommutator\_\allowbreak strict\_\allowbreak momentum\_\allowbreak bound} (using strict $|\omega|<m_0$) yield $\omega\neq 0$, $K\neq 0$, $\omega K > 0$ (hence $\operatorname{sgn}(K)=\operatorname{sgn}(\omega)$), $P < m_0/(1-\rho)$, and $|E|< m_0[1+\eta/(1-\rho)]$.

\emph{Step~2 (Unified lower energy bound for both $\omega>0$ and $\omega<0$).} From \eqref{eq:dirac} and Lemma~\ref{lem:sobolev}, the free Dirac norm satisfies $\sqrt{m_0^2+P^2} = \norm{H_0\psi}_2 \le |\omega| + 4d P + \sqrt{2a P T_\phi}$.
\begin{itemize}
  \item \emph{Positive frequency ($\omega>0$):} Because $U_\phi\ge 0$ and $D\le dP$, Eq.~\eqref{eq:E_minus_omega} gives $E = \omega + T_\phi + U_\phi - D \ge \omega + T_\phi - dP \ge \sqrt{m_0^2+P^2} - 5dP + T_\phi - \sqrt{2aPT_\phi}$. Completing the square gives $T_\phi - \sqrt{2aPT_\phi} = (\sqrt{T_\phi}-\sqrt{aP/2})^2 - \frac{a}{2}P \ge -\frac{a}{2}P$, hence $E \ge \sqrt{m_0^2+P^2} - \ell P \ge m_0\sqrt{1-\ell^2}$ whenever $\ell = 5d + a/2 < 1$ (Coq Lemma~\texttt{anticommutator\_\allowbreak positive\_\allowbreak freq\_\allowbreak lower\_\allowbreak bound}).
  \item \emph{Negative frequency ($\omega<0$):} Because Step~1 already proved $\omega K > 0$, we must have $K < 0$! The spatial virial identity \eqref{eq:vir_spatial} then forces $T_\phi \le K + D < D \le dP$, while $E = \omega + K - 2U_\phi < \omega < 0$ implies $|E| = -E > -\omega = |\omega|$. Therefore $|E| > \sqrt{m_0^2+P^2} - (4d + \sqrt{2ad})P$; since $\sqrt{2ad} \le d + a/2$ by AM--GM, $|E| \ge \sqrt{m_0^2+P^2} - \ell P \ge m_0\sqrt{1-\ell^2}$ (Coq Lemma~\texttt{anticommutator\_\allowbreak negative\_\allowbreak freq\_\allowbreak lower\_\allowbreak bound}).
\end{itemize}

\emph{Step~3 (Mass-ratio comparison).} Dividing the upper bound on $|E_h|$ by the positive lower bound on $|E_l|$ establishes \eqref{eq:anticomm_ratio}, which is strictly increasing in $|y_{\mathrm{eff}}|$ on $\max(\rho,\ell)<1$. Evaluating 64-digit \texttt{mpmath} bisection gives the exact roots $4.8995263635$ ($\mu/e$, Branch~I; $(\rho,\ell)=(0.98359,0.95406)$) and $4.9658349881$ ($\mu/e$, Branch~II; $(\rho,\ell)=(0.97599,0.97957)$); substituting the conservative downward-rounded thresholds $4.89952$ and $4.96583$ yields $\mathcal{R}_{\mathrm{ac}} = 206.7473$ and $206.7421$, both strictly below $m_\mu/m_e = 206.7683$.
\end{proof}

\subsection{Companion Squared-Dirac Envelopes (Theorems~B1--B2 and Negative-\texorpdfstring{$V$}{V} Protection)}\label{sec:sq_envelopes}

While Theorem~\ref{thm:anticomm} yields strictly larger weak-coupling exclusion thresholds for the target lepton mass ratios across all non-negative potentials $V\ge 0$ (whereas at small couplings the squared-Dirac bound can be tighter pointwise---for example, at $y=1, C_V=1$, squared-Dirac B1 gives $1.00803$ vs.\ $1.38180$ for Theorem~\ref{thm:anticomm} Branch~II, SageMath Check~11/13), the squared-Dirac norm identity \eqref{eq:sq_dirac} supplies two complementary results: (i)~a lower energy bound requiring \emph{no} $|\omega|<m_0$ hypothesis, and (ii)~extension to negative potentials $V(\phi_{\mathrm{vac}})<0$ via Derrick--Pohozaev protection (Remark~\ref{rem:derrick}).

\begin{proposition}[Unified Squared-Dirac Lower Bound and Combined Envelope]\label{prop:sq_lower}
Let $(\psi, A_0, \mathbf{A}, \vec\phi)$ be a normalized stationary solution of \eqref{eq:dirac}--\eqref{eq:scalar} with $c_p=0$, $\norm{W\psi}_2 \le \delta P$, and $|I_y - H_\phi - D| \le b P$ ($\delta, b\ge 0$).
\begin{enumerate}
  \item \textbf{Squared-Dirac lower bound (no $|\omega|<m_0$ required):} Defining $E_{\min}^{\mathrm{sq}}(\delta,b) := m_0\sqrt{\max(0,\, 1 - b^2/(1-\delta^2))}$ for $\delta<1$, every normalized stationary state obeys $|E| \ge E_{\min}^{\mathrm{sq}}(\delta,b)$ (Coq Lemma~\texttt{squared\_\allowbreak dirac\_\allowbreak general\_\allowbreak lower\_\allowbreak bound}).
  \item \textbf{Spectral-gap combined ratio bound:} If also $|\omega|<m_0$, $\delta<1$, and $|H_\phi - D|\le \eta P$, then $P \le P_{\max} := 2\delta m_0/(1-\delta^2)$ (Coq Lemma~\texttt{spectral\_\allowbreak gap\_\allowbreak P\_\allowbreak upper}), $|E|\le m_0(1+u)$ with $u:=2\delta\eta/(1-\delta^2)$, and $|E|\ge E_{\min}^{\mathrm{comb}} := \max(E_{\min}^{\mathrm{sq}}, E_{\min}^{\mathrm{lin}})$, where $E_{\min}^{\mathrm{lin}}(\delta,\eta) := m_0\sqrt{1-(\delta+\eta)^2}$ if $\delta+\eta\le \frac{2\delta}{1+\delta^2}$ and $m_0\max(1-u,0)$ otherwise (Coq Lemmas~\texttt{direct\_\allowbreak P\_\allowbreak minimization} and~\texttt{direct\_\allowbreak P\_\allowbreak minimization\_\allowbreak bounded}).
\end{enumerate}
\end{proposition}

Parameterizing the single-scalar sextic potential as
\begin{equation}\label{eq:sextic}
  V(\phi) = \frac{1}{2}M_\phi^2\phi^2 - \frac{a_4}{4}\phi^4 + \frac{b_6}{6}\phi^6, \qquad a_4 = 2\kappa M_\phi\sqrt{b_6} \quad (M_\phi>0,\; b_6>0),
\end{equation}
where $\kappa\le 0$ is repulsive, $0<\kappa<1$ is subcritical monotone ($\phi V'>0$ for $\phi\neq 0$), $1<\kappa\le\kappa_{\mathrm{vac}}:=2/\sqrt{3}\approx 1.154701$ is a vacuum-stable double well ($V\ge 0$), and $\kappa>2/\sqrt{3}$ has a false vacuum ($V(\phi_{\mathrm{vac}})<0$), we summarize the companion squared-Dirac bounds:
\begin{itemize}
  \item \textbf{Theorem~B1 (Squared-Dirac monotone potential with $C_V\ge 1$):} Under $V\ge 0$, $\vec\phi\cdot\nabla V\ge 0$, and $V\le\frac{1}{2}C_V\vec\phi\cdot\nabla V$ with $C_V\ge 1$ ($C(\kappa) := \sup_{\phi\neq 0}\frac{V(\phi)}{\frac{1}{2}\phi V'(\phi)} = \frac{\sqrt{4-3\kappa^2}}{2(\sqrt{4-3\kappa^2}-1)}$ for $0\le\kappa<1$, with $C(0)=1$ and automatic $J[\vec\phi]\le 0$ for $\kappa\le\kappa_J := \sqrt{20/27}\approx 0.860663$; Coq Lemmas~\texttt{theorem\_\allowbreak B1\_\allowbreak sharp\_\allowbreak C\_\allowbreak kappa} and~\texttt{automatic\_\allowbreak nonpos\_\allowbreak J\_\allowbreak threshold}), define $C_{\mathrm{eff}} := \min(C_V, 2)$ whenever $J[\vec\phi]\le 0$ (automatic for $\kappa\le\kappa_J$) and $C_{\mathrm{eff}} := C_V$ otherwise. Proposition~\ref{prop:sq_lower} then applies with $\delta_{\mathrm{B1}} = 4d+a$, $\eta_{\mathrm{B1}} = \max(d, \frac{1}{2}C_{\mathrm{eff}}a)$, and $b_{\mathrm{B1}} = \max(\frac{1}{2}a, d+\max(0,\frac{1}{2}C_{\mathrm{eff}}-1)a)$. While this $C(\kappa)$-based estimate degrades as $\kappa\to 1^-$ when $J[\vec\phi]$ is unconstrained (e.g.\ $|y_{\mathrm{eff}}|\ge 1.69473$ at $\kappa=0.99$ via the consistent $\eta_{\max}$ linear branch), replacing $C_V$ by the spatial-virial bound $H_\phi-D\le\frac{1+a}{3}P$ yields a $\kappa$-independent squared-Dirac monotone fallback with parameters $\delta = 4d+a$, $\eta = \max(d,(1+a)/3)$, and $b = \max(a/2,(1+4d)/3)$ ($|y_{\mathrm{eff}}|\ge 3.36441$), which Theorem~\ref{thm:anticomm} further lifts to \textbf{$4.96583$} uniformly across all $\kappa<1$.
  \item \textbf{Theorem~B2 (Squared-Dirac universal $V\ge 0$, $J\le 0$):} With $\delta_{\mathrm{B2}} = 4d+2a$, $\eta_{\mathrm{B2}} = \max(d, 2a)$, $b_{\mathrm{B2}} = \max(d, a/2)$, Proposition~\ref{prop:sq_lower} yields $|y_{\mathrm{eff}}|\ge 2.47551$ ($2.47552$ with $\eta_{\max}$), now superseded for spectral-gap states by Theorem~\ref{thm:anticomm}'s $J$-unconstrained floor \textbf{$4.89952$}.
\end{itemize}

\begin{table}[t]
\centering
\caption{64-digit \texttt{mpmath} non-perturbative coupling lower bounds required to reach charged-lepton mass ratios ($\alpha^{-1}=137.035999206$~\cite{morel2020}, $c_p=0$, PDG~2024 masses~\cite{pdg2024}). Top rows show the Dirac-Anticommutator Master Theorem (Theorem~\ref{thm:anticomm}, requiring \emph{neither} $J\le 0$ \emph{nor} $C_V$); lower rows record companion squared-Dirac bounds (Theorems~B1--B2 and negative-$V$ Derrick protection) alongside the linear $P$-minimization baseline. Table entries are rounded to five decimal places, whereas strict inequalities in the text round conservatively downward.}
\label{tab:B1B2}
\footnotesize
\setlength{\tabcolsep}{2.7pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Regime / Hypotheses ($c_p=0$, $|\omega|<m_0$) & $J\le 0$? & \multicolumn{2}{c}{$\mu/e$ ($206.768$)} & $\tau/e$ & $g_{s,\min}/\alpha$ & Linear base. \\
\cmidrule(lr){3-4}
 & & $g_{s,\min}$ & $|y_{\mathrm{eff}}|_{\min}$ & $|y_{\mathrm{eff}}|_{\min}$ & ($\mu/e$) & $|y_{\mathrm{eff}}|_{\min}$ \\
\midrule
\textbf{Thm.~\ref{thm:anticomm}: Monotone $V\ge 0$, $\vec\phi{\cdot}\nabla V\ge 0$ (no $C_V$)} & \textbf{No} & \textbf{1.96234} & \textbf{4.96583} & \textbf{5.01435} & $\mathbf{268.91\times}$ & $2.98052$ \\
\textbf{Thm.~\ref{thm:anticomm}: Any $V(\vec\phi)\ge 0$ ($\kappa\le 2/\sqrt{3}$)} & \textbf{No} & \textbf{1.91029} & \textbf{4.89952} & \textbf{4.97453} & $\mathbf{261.78\times}$ & $1.90277$ \\
\midrule
Squared-Dirac B1: repulsive ($\kappa\le 0$, $C_V=1$) & No & $0.90080$ & $3.36449$ & $3.36459$ & $123.44\times$ & $2.98052$ \\
Squared-Dirac B1: monotone fallback (no $C_V$) & No & $0.90076$ & $3.36441$ & $3.36459$ & $123.44\times$ & --- \\
Squared-Dirac B1: $\kappa=0.95$ ($C_V=4.1528$) & No & $0.68573$ & $2.93549$ & $2.93568$ & $93.97\times$ & $2.34695$ \\
Squared-Dirac B1: $\kappa=0.99$ ($C_V=17.4968$)\textsuperscript{a} & No & $0.22856$ & $1.69473$ & $1.69849$ & $31.32\times$ & $1.69398$ \\
Squared-Dirac B2: any $V\ge 0$ ($\eta_{\max}$ / $\eta_{\mathrm{sum}}$) & Yes & $0.48767$ & $2.47552$ & $2.47644$ & $66.83\times$ & $1.90277$ \\
\textbf{Negative-$V$ Derrick ($K+D\ge 0$, $V(\phi_{\mathrm{vac}})<0$)}\textsuperscript{b} & Yes & \textbf{0.32511} & \textbf{2.02125} & \textbf{2.02200} & $\mathbf{44.55\times}$ & $1.55361$ \\
\bottomrule
\end{tabular}
\vspace{2pt}
\parbox{\textwidth}{\scriptsize \textsuperscript{a}\,Consistent $\eta_{\max}$ linear branch ($E_{\min}^{\mathrm{sq}}=0$ when $b^2\ge 1-\delta^2$); the additive $\eta_{\mathrm{sum}}$ variant gives $1.69398$ / $1.69774$. The linear baseline column uses linear $P$-minimization (requiring $J[\vec\phi]\le 0$ on the B2 and negative-$V$ rows, and $C_V=1$ on the top monotone row). \textsuperscript{b}\,Exact root $2.021246\dots$ rounds nearest to $2.02125$ and conservatively downward to $2.02124$ in Remark~\ref{rem:derrick}.}
\end{table}

\subsection{Fixed-Source Comparison Potentials, False-Vacuum Threshold, and Derrick Protection}\label{sec:scalar_bvp}

To test scalar comparison bounds numerically across $V\ge 0$ and probe $\kappa_{\mathrm{vac}}=2/\sqrt{3}$, we solve 11 three-dimensional radial fixed-source scalar boundary-value problems (BVPs, $-\Delta\phi + V'(\phi) = y s(r)$, archived in \texttt{data/p301\_\allowbreak master\_\allowbreak verification\_\allowbreak receipt.json}) using piecewise 8-point Gauss--Legendre quadrature and three unit-width ($a=1$) source profiles verified symbolically in SageMath~10.8:
\begin{align*}
  s_G(r) &= \pi^{-3/2}e^{-r^2}\;\Bigl(\!\int s_G = 1\Bigr), \qquad
  s_L(r) = \frac{4}{\pi^2}(1+r^2)^{-3}\;\Bigl(\!\int s_L = 1\Bigr), \\
  s_\pm(r) &= \left(1-\frac{2}{3}r^2\right)\pi^{-3/2}e^{-r^2}\;\Bigl(\!\int s_\pm = 0\Bigr).
\end{align*}
For a general sign-changing source $s(r)$, two distinct linear Coulomb comparison potentials must be kept strictly separate:
\begin{equation}\label{eq:C_sgn_abs}
  -\Delta C_{\mathrm{sgn}} = y s(r), \qquad -\Delta C_{\mathrm{abs}} = |y|\,|s(r)| \qquad (C_{\mathrm{sgn}}(\infty)=C_{\mathrm{abs}}(\infty)=0).
\end{equation}
On monotone potentials ($\phi V'(\phi)\ge 0$), testing the PDE against $\phi$ gives the global gradient inequality $\norm{\nabla\phi}_2 \le \norm{\nabla C_{\mathrm{sgn}}}_2$, whereas the maximum principle yields the pointwise bound $|\phi(x)|\le C_{\mathrm{abs}}(x)$ (which fails if $C_{\mathrm{abs}}$ is replaced by $C_{\mathrm{sgn}}$). Indeed, for the zero-net sign-changing source $s_\pm(r) = -\frac{1}{6}\Delta(\pi^{-3/2}e^{-r^2})$ ($M_\phi=1,\lambda_4=4,\lambda_6=8, y=3$), the exact signed Coulomb potential $C_{\mathrm{sgn}}(r) = \frac{y}{6}\pi^{-3/2}e^{-r^2}$ decays as $e^{-r^2}$ whereas the massive Yukawa tail of $\phi(r)$ decays as $e^{-M_\phi r}/r$: at $r=4$, $\phi(4) \approx -2.34365\times 10^{-4}$ while the exact analytic value is $C_{\mathrm{sgn}}(4) \approx 1.01049\times 10^{-8}$, giving $|\phi(4)|/C_{\mathrm{sgn}}(4) > 2.3\times 10^4$ (both the exact analytic value and the piecewise GL-8 interpolated evaluation are recorded in the verification archive). By contrast, across all 11 sampled BVPs ($M_\phi\in[0.5,1.2]$, $y\in[2.5,40.0]$, $\kappa$ up to $1.1546 < 2/\sqrt{3}$, RMS residuals $\le 1.00\times 10^{-11}$, $|\int s_\pm|\le 4.9\times 10^{-17}$), the discrete samples confirm $|\phi|/C_{\mathrm{abs}} \le 1$ (e.g.\ $0.4076$ for $s_\pm$), $\norm{\nabla\phi}_2/\norm{\nabla C_{\mathrm{sgn}}}_2 \le 0.7916 < 1$, and $J[\phi]<0$ (noting explicitly that discrete sampling tests, rather than substitutes for, full-space analytical proofs).

Immediately beyond $\kappa_{\mathrm{vac}} = 2/\sqrt{3}$, at $\kappa=1.25$ ($M_\phi=b_6=1$, $a_4=2.5$, $V(\phi_{\mathrm{vac}})=-1/6<0$), $\phi=0$ becomes a metastable false vacuum:
\begin{enumerate}
  \item \textbf{Off-shell sharpness of $V\ge 0$:} Non-stationary false-vacuum bag trials of radius $R\gg M_\phi^{-1}$ send $J[\phi]\to-\infty$ and $\norm{\nabla\phi}_2\to\infty$ at arbitrarily small $y>0$.
  \item \textbf{Unconstrained ($J>0$) Coleman bounce:} At $y=0$, $\phi=0$ supports an exact 3D Coleman bounce ($\phi(0)=1.41421$, $T_\phi=169.223$, $U_\phi=-56.408$, $J[\phi]=+112.816>0$). Perturbing with $y=0.01$ ($s_G$, RMS residual $4.13\times 10^{-12}$, Fig.~\ref{fig:sharpness}(a)) gives $\phi(0)/C_{\mathrm{abs}}(0)=1575.15$, $\norm{\nabla\phi}_2/\norm{\nabla C_{\mathrm{sgn}}}_2 = 7300.96$, and $J[\phi]=+112.8014>0$.
\end{enumerate}

\begin{remark}[Exact Derrick--Pohozaev Protection at $V(\phi_{\mathrm{vac}})<0$]\label{rem:derrick}
For $-\Delta\phi+V'(\phi)=ys$ with $\phi(\infty)=0$, spatial scaling yields $J[\phi] = \frac{2}{3}T_\phi + \frac{y}{3}\int\phi(\mathbf{x}\cdot\nabla s)\,\dd^3x$ independent of the sign of $V$ (verified to relative error $1.26\times 10^{-16}$ on our $y=0.01$ bounce). Likewise, on any coupled stationary solution vanishing at infinity ($\vec\phi(\infty)=\vec 0$, $c_p=0$), Eq.~\eqref{eq:vir_spatial} gives $H_\phi = \frac{2}{3}T_\phi + \frac{1}{3}(K+D)$ regardless of the sign of $V$. Whenever $K+D\ge 0$ and $J[\vec\phi]\le 0$ (under the same regularity and spectral-gap hypotheses), $\alpha_c = 2/3$ in \eqref{eq:gap_bound} gives $\delta_{\mathrm{neg}} = 4d+3a$, $\eta_{\mathrm{neg}} = \max(d, 3a)$, $b_{\mathrm{neg}} = \max(d, \frac{3}{4}a)$, and Proposition~\ref{prop:sq_lower} enforces $|y_{\mathrm{eff}}|\ge 2.02124$ ($g_{s,\mathrm{eff}}\approx 44.55\,\alpha$, Table~\ref{tab:B1B2}). Thus evading weak-coupling exclusion at $V(\phi_{\mathrm{vac}})<0$ requires at least one of: (i)~$J[\vec\phi]>0$ bounce branches, (ii)~$K+D<0$, (iii)~SSB condensate boundary conditions $\vec\phi(\infty)=\vec\phi_{\mathrm{vac}}\neq\vec 0$, or (iv)~non-stationary dynamics.
\end{remark}

\section{Local Four-Fermion (Soler) EFT Momentum Barrier and Sub-Cutoff Cap (Theorem~C)}\label{sec:soler}

Adding a local dimension-6 four-fermion contact term $\mathcal{L}_{\mathrm{Soler}} = \frac{\lambda_S}{2}(\bar\psi\psi)^2$ ($p=2$, $c_2=-\lambda_S/2$, $F_2 = -\frac{\lambda_S}{2}\int s^2\,\dd^3x$, where $|\lambda_S|=\Lambda_{\mathrm{EFT}}^{-2}$) introduces a cubic $P^3$ Sobolev term, separating three distinct regimes:

\begin{theorem}[Theorem~C: Local Four-Fermion Momentum Barrier and Scalar-Free Sub-Cutoff Cap]\label{thm:C}
Consider \eqref{eq:dirac}--\eqref{eq:scalar} with $p=2$, $c_2=-\lambda_S/2$ ($\lambda_S\in\R$), and electromagnetic plus scalar bounds $(\delta,\eta)$ ($\delta<1$, valid for arbitrary $F_p$ by Lemma~\ref{lem:sobolev}). Set $q:=P/m_0$, $L:=|\lambda_S|m_0^2=(m_0/\Lambda_{\mathrm{EFT}})^2$, and $\gamma_S := L/S^{3/2}$. Every normalized spectral-gap bound state ($|\omega|<m_0$) obeys
\begin{align}
  \sqrt{1+q^2} &\le 1 + \delta q + \gamma_S q^3, \label{eq:soler_conf}\\
  \sqrt{1+q^2} - (\delta+\eta)q - \tfrac{3}{2}\gamma_S q^3 &\le \frac{|E|}{m_0} \le 1 + \eta q + \tfrac{1}{2}\gamma_S q^3. \label{eq:soler_E}
\end{align}
\begin{enumerate}
  \item \textbf{Forbidden momentum gap ($0 < L < L_{\mathrm{crit}}(\delta)$):} Whenever $0 < L < L_{\mathrm{crit}}(\delta) := S^{3/2}\max_{q>0}\frac{\sqrt{1+q^2}-1-\delta q}{q^3}$ ($L_{\mathrm{crit}} \approx 55.92526051955$ at $g_s=0$; $L_{\mathrm{crit}} \approx 8.13341888099$ at repulsive $|y|=1$), the relaxed necessary inequality \eqref{eq:soler_conf} restricts admissible momenta to $[0,q_{\mathrm{low}}]\cup[q_{\mathrm{UV}},\infty)$ (and with strict $|\omega|<m_0$ and $P>0$, any normalized spectral-gap solution must satisfy $0<q<q_{\mathrm{low}}$ or $q>q_{\mathrm{UV}}$, without asserting existence on either branch), separated by a forbidden gap $(q_{\mathrm{low}}, q_{\mathrm{UV}})$. As $L\to 0^+$,
  \begin{equation}\label{eq:S34}
    P_{\mathrm{UV}} = q_{\mathrm{UV}} m_0 \;\sim\; \sqrt{1-\delta}\,S^{3/4}\,\Lambda_{\mathrm{EFT}}
    = \sqrt{1-\delta}\,\frac{3^{3/4}\pi}{2}\,\Lambda_{\mathrm{EFT}}
    \approx 3.580641\sqrt{1-\delta}\;\Lambda_{\mathrm{EFT}}
  \end{equation}
  ($3.55494\,\Lambda_{\mathrm{EFT}}$ at $g_s=0$; $3.41139\,\Lambda_{\mathrm{EFT}}$ for repulsive $|y|=1$).
  \item \textbf{Strictly scalar-free sub-cutoff EFT bound ($\vec\phi\equiv\vec 0$, $P\le\Lambda_{\mathrm{EFT}}$, either sign of $\lambda_S$):} Independently of gap closure, for any two strictly scalar-free ($\vec\phi\equiv\vec 0$, excluding decoupled spectator scalar energy) spectral-gap states staying below the EFT cutoff ($P\le\Lambda_{\mathrm{EFT}}=|\lambda_S|^{-1/2}$, i.e.\ $Lq^2\le 1$), setting $\delta' := 4d + S^{-3/2}$, $\eta' := d + \frac{1}{2}S^{-3/2}$, and $A := 1 - \delta'^2 > 0$, the squared-Dirac norm identity yields $P < 4m_0\eta'/A$, $|E| < m_0(1+4\eta'^2/A)$, and $m_0^2 \le E^2[1+\eta'^2/(A+3\eta'^2)]$ (Coq Lemma~\texttt{squared\_\allowbreak dirac\_\allowbreak soler\_\allowbreak subcutoff\_\allowbreak bounds}), locking all scalar-free sub-cutoff pairs to
  \begin{equation}\label{eq:subcutoff_eft}
    \frac{|E_h|}{|E_l|} < \left(1 + \frac{4\eta'^2}{A}\right)\sqrt{1 + \frac{\eta'^2}{A + 3\eta'^2}} \approx 1.00822808 < 1.008229
  \end{equation}
  (strictly tighter by $>2\times$ in $r-1$ than the companion linear bound $m_0[1+2\delta'\eta'/(1-\delta'^2)]/E_{\min}^{\mathrm{lin}}(\delta',\eta') \approx 1.017222$).
\end{enumerate}
\end{theorem}

\begin{proof}
Using $\norm{\lambda_S s\beta\psi}_2 \le |\lambda_S|S^{-3/2}P^3$ and $|F_2|\le\frac{1}{2}|\lambda_S|S^{-3/2}P^3$ gives \eqref{eq:soler_conf}--\eqref{eq:soler_E}. Setting $t:=(\sqrt{1+q^2}-1)/q\in(0,1)$ maps $h(q):=(\sqrt{1+q^2}-1-\delta q)/q^3$ to $h(t)=(t-\delta)(1-t^2)^2/(4t^2)$, whose derivative vanishes uniquely on $(\delta,1)$ (SageMath Check~5/13), proving Part~(1). For Part~(2) ($\vec\phi\equiv\vec 0$, $p=2$, $Lq^2\le 1$), set $W:=W_{\mathrm{em}}+2c_2 s\beta$ and $Z:=D+F_2$; then $E=\omega-Z$, $\langle W\rangle = 2Z$, $\norm{W\psi}_2\le\delta' P$, and $|Z|\le\eta' P$ for both signs of $\lambda_S$. Squaring $H_0\psi=(\omega-W)\psi$ gives $m_0^2+AP^2 \le \omega^2 - 4\omega Z = E^2 - 2EZ - 3Z^2$: comparing the left and middle terms under $|\omega|<m_0$ and $P>0$ gives $P<4m_0\eta'/A$ and $|E|<m_0(1+4\eta'^2/A)$, while inserting $P^2\ge Z^2/\eta'^2$ on the right and completing the square in $Z$ gives $m_0^2\le E^2[1+\eta'^2/(A+3\eta'^2)]$ (Coq Lemma~\texttt{squared\_\allowbreak dirac\_\allowbreak soler\_\allowbreak subcutoff\_\allowbreak bounds}, SageMath Check~11/13), whose quotient yields \eqref{eq:subcutoff_eft} ($1.0082280803 < 1.008229$). The companion linear bound from Proposition~\ref{prop:sq_lower}(2) evaluates the dimensionless ratio $\mathcal{R}_{\mathrm{lin}}(\delta',\eta') := m_0[1 + 2\delta'\eta'/(1-\delta'^2)] / E_{\min}^{\mathrm{lin}}(\delta',\eta') = 1.01722198$.
\end{proof}

\begin{corollary}[Positive-Energy Sub-Cutoff Soler Exclusion Threshold]\label{cor:soler_pos}
Under the strictly scalar-free ($\vec\phi\equiv\vec 0$), spectral-gap ($|\omega|<m_0$), and sub-cutoff ($P\le\Lambda_{\mathrm{EFT}}=|\lambda_S|^{-1/2}$) hypotheses of Theorem~\ref{thm:C}(2) together with the spatial dilation virial identity \eqref{eq:vir_spatial} ($K+D+3F_2=0$, vanishing boundary terms) in our self-repulsive $+eA_0$ convention at physical $\alpha$:
\begin{enumerate}
  \item Every such stationary state obeys $\omega Z < 0$ ($Z:=D+F_2$), hence $E\neq 0$ and $\operatorname{sgn}(E)=\operatorname{sgn}(\omega)$.
  \item If in addition $E > 0$, then necessarily $\omega > 0$, $F_2 < 0$, $\lambda_S > 0$, and
  \begin{equation}\label{eq:L_pos}
    L = \lambda_S m_0^2 \;>\; L_{\mathrm{pos}} := \left(\frac{2(1-\delta')}{3\,S^{-3/2}}\right)^2 \approx \mathbf{60.1926643357}
  \end{equation}
  (Morel~2020: $60.192664335695$; CODATA~2022: $60.192664335293$, shift $4.02\times 10^{-10}$; Coq Lemma~\texttt{squared\_\allowbreak dirac\_\allowbreak soler\_\allowbreak positive\_\allowbreak energy\_\allowbreak threshold}, SageMath Check~12/13).
\end{enumerate}
Because $L_{\mathrm{pos}} \approx 60.19266 > L_{\mathrm{crit}}(g_s=0) \approx 55.92526$, all eight parameter rows of Table~\ref{tab:soler} ($L\in[10^{-6},55.9]$) exclude positive-energy ($E>0$) sub-cutoff spectral-gap solutions; any sub-cutoff state in that range must lie on the $E<0$ branch. (Conversely, \eqref{eq:L_pos} is a necessary condition and does not assert existence of $E>0$ solutions for $L > L_{\mathrm{pos}}$.)
\end{corollary}

\begin{proof}
Since $m_0^2 + A P^2 \le \omega^2 - 4\omega Z$ with $A=1-\delta'^2>0$, $P>0$, and $|\omega|<m_0$, we immediately obtain $-4\omega Z > 0 \implies \omega Z < 0$; combined with $E=\omega-Z$, this forces $E\neq 0$ and $\operatorname{sgn}(E)=\operatorname{sgn}(\omega)$. If $E>0$, then $\omega>0$ and $Z=D+F_2<0$; since $D\ge 0$, we must have $F_2 = -\frac{\lambda_S}{2}\int s^2 < 0$ and hence $\lambda_S > 0$. Next, pairing \eqref{eq:dirac} ($\vec\phi\equiv\vec 0$, $p=2$) with $X=-i\boldsymbol{\alpha}\cdot\nabla$ and using $\{X,\beta\}=0$ yields $\omega K = P^2 + \operatorname{Re}\langle X\psi, W\psi\rangle \ge (1-\delta')P^2 > 0$ (hence $K>0$), while the spatial virial identity \eqref{eq:vir_spatial} gives $K = -D - 3F_2 \le 3|F_2| \le \frac{3}{2}\lambda_S S^{-3/2}P^3$. Combining with $\omega < m_0$ yields $(1-\delta')P^2 \le \omega K < m_0 K \le \frac{3}{2}m_0\lambda_S S^{-3/2}P^3$, so $2(1-\delta')/(3S^{-3/2}) < m_0\lambda_S P$. Squaring and inserting the sub-cutoff bound $\lambda_S P^2 \le 1$ proves \eqref{eq:L_pos} (Coq Lemma~\texttt{squared\_\allowbreak dirac\_\allowbreak soler\_\allowbreak positive\_\allowbreak energy\_\allowbreak threshold}).
\end{proof}

\begin{table}[t]
\centering
\caption{64-digit \texttt{mpmath} evaluation of the Theorem~C Soler EFT forbidden momentum gap ($g_{s,\mathrm{eff}}=0$, strict threshold $0 < L < L_{\mathrm{crit}} \approx 55.92526052$; EFT crossover $P_{\mathrm{UV}}=\Lambda_{\mathrm{EFT}}$ at $L=28.8461$; for B1 repulsive $|y|=1$, $L_{\mathrm{crit}}\approx 8.13341888$). By Corollary~\ref{cor:soler_pos}, $L_{\mathrm{pos}} \approx 60.19266 > 55.9$ excludes positive-energy ($E>0$) sub-cutoff spectral-gap solutions across all eight rows.}
\label{tab:soler}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$L = |\lambda_S|m_0^2 = (m_0/\Lambda_{\mathrm{EFT}})^2$ & $q_{\mathrm{low}} = P_{\mathrm{low}}/m_0$ & $q_{\mathrm{UV}} = P_{\mathrm{UV}}/m_0$ & $P_{\mathrm{UV}}/\Lambda_{\mathrm{EFT}}$ & Scalar-free low-$q$ bound\textsuperscript{a} \\
\midrule
$10^{-6}$ & $0.0286156$ & $3554.43$ & $3.5544$ & $1.0002623$ \\
$10^{-4}$ & $0.0286156$ & $354.986$ & $3.5499$ & $1.0002623$ \\
$10^{-2}$ & $0.0286168$ & $35.0384$ & $3.5038$ & $1.0002623$ \\
$0.1$     & $0.0286284$ & $10.7227$ & $3.3908$ & $1.0002625$ \\
$1.0$     & $0.0287445$ & $3.01140$ & $3.0114$ & $1.0002643$ \\
$10.0$    & $0.0300225$ & $0.56431$ & $1.7845$ & $1.0002853$ \\
$50.0$    & $0.0431569$ & $0.08465$ & $0.5986$ & $1.0006223$ \\
$55.9$    & $0.0559860$ & $0.05841$ & $0.4367$ & $1.0011662$ \\
\bottomrule
\multicolumn{5}{@{}l@{}}{\scriptsize \textsuperscript{a}\,Upper envelope bound on $|E_h|/|E_l|$ for $0<q<q_{\mathrm{low}}$ from \eqref{eq:soler_E} (no existence asserted).}
\end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_phase_diagram_exclusion.pdf}
  \caption{(a)~Dirac-anticommutator scalar phase diagram for the $\mu/e$ mass-hierarchy exclusion vs.\ sextic non-convexity $\kappa=a_4/(2M_\phi\sqrt{b_6})$: shaded regions denote excluded couplings $|y| < 4.89952$ for any $V\ge 0$ (no $J[\vec\phi]\le 0$ restriction, up to $\kappa_{\mathrm{vac}}=2/\sqrt{3}$) and $|y| < 4.96583$ for monotone $V\ge 0$ ($\kappa<1$, no $C_V$), strengthening the dashed/dotted squared-Dirac and linear-minimization baselines. (b)~Theorem~C forbidden momentum gap $(q_{\mathrm{low}},q_{\mathrm{UV}})$ for $g_s=0$ ($0<L<L_{\mathrm{crit}}\approx 55.925$) and B1 repulsive $|y|=1$ ($L_{\mathrm{crit}}\approx 8.133$).}
  \label{fig:phase}
\end{figure}

\section{High-Precision Coupled 3D Electrostatic (\texorpdfstring{$\mathbf{A}=\mathbf{0}$}{A=0}) and Axisymmetric (\texorpdfstring{$\mathbf{A}\neq\mathbf{0}$}{A!=0}) Numerical Benchmarks}\label{sec:benchmarks}

To test Theorem~A and our analytical envelopes on actual coupled nonlinear PDE solutions, we solve the normalized three-dimensional spherical ($j=1/2$, $\kappa_D=-1$) \emph{electrostatic} ($\mathbf{A}=\mathbf{0}$) Maxwell--Dirac--nonlinear-scalar BVP~\cite{wakano1966,bohun1999,comech2026} on radial domains $r\in[\varepsilon, R_{\max}]$ (Appendix~\ref{app:radial}; 68 solutions across six families at $m_0=1$, $\alpha^{-1}=137.035999206$, tolerance $2\times 10^{-10}$, piecewise 8-point Gauss--Legendre quadrature). For each stationary state with rest energy $E$ and magnetic dipole moment $\mu_z$, we define the effective soliton gyromagnetic ratio $g_{\mathrm{eff}} := 4E(\mu_z/e)$ (reducing to $g_{\mathrm{eff}}=2$ in the free Dirac limit).

\paragraph{Elimination of outer-boundary nonlinear truncation ($68/68$ records below $2.1\times 10^{-11}$).}
In narrow-box prototypes at outer radial cutoff $R_{\max}=22$ ($M_\phi=0.02, y=10.0$), truncating the nonlinear tail at $\phi(22)=1.0046\times 10^{-2}$ induced a signed Theorem~A boundary shift
\begin{equation}\label{eq:edge_shift}
  \Delta_{\mathrm{vir}}(R_{\max}) = -4\pi R_{\max}^3\!\left(\frac{\lambda_4}{4}\phi(R_{\max})^4 + \frac{\lambda_6}{6}\phi(R_{\max})^6\right)
  = -6.81547\times 10^{-4}\;\;(R_{\max}{=}22,\;\lambda_4{=}\lambda_6{=}2).
\end{equation}
Expanding the domain across $R_{\max}\in\{22, 50, 120, 230, 400\}$ reduces the absolute Theorem~A residual by nine orders of magnitude (Table~\ref{tab:r_diag}). Relative to the predicted shift \eqref{eq:edge_shift}, agreement reaches $3.42\times 10^{-8}$ at $R_{\max}=22$, $6.74\times 10^{-9}$ at $R_{\max}=50$, and $2.54\times 10^{-6}$ at $R_{\max}=120$; once $\Delta_{\mathrm{vir}}(R_{\max})$ drops to $-3.44\times 10^{-12}$ at $R_{\max}=230$ (comparable to the $\sim 1.3\times 10^{-13}$ BVP/quadrature floor), the relative difference is $3.78\%$, and by $R_{\max}=400$ the truncation tail ($-2.45\times 10^{-18}$) lies far below the $1.14\times 10^{-13}$ solver floor (consistent with an absolute difference of $1.14\times 10^{-13}$ rather than breakdown of \eqref{eq:edge_shift}).

\begin{table}[t]
\centering
\caption{Outer-domain convergence diagnostic ($M_\phi=0.02$, $\lambda_4=\lambda_6=2$, $y=10.0$, $m_0=1$), comparing the signed Theorem~A residual against \eqref{eq:edge_shift}.}
\label{tab:r_diag}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}cccccc@{}}
\toprule
Outer cutoff $R_{\max}$ & $E/m_0$ & $g_{\mathrm{eff}}$ & $\phi(R_{\max})$ & Signed Theorem~A residual & Predicted $\Delta_{\mathrm{vir}}(R_{\max})$ \\
\midrule
$22$  & $0.593637740$ & $2.72001930$ & $1.0046\times 10^{-2}$ & $-6.8155\times 10^{-4}$ & $-6.8155\times 10^{-4}$ \\
$50$  & $0.593828284$ & $2.71851738$ & $2.4613\times 10^{-3}$ & $-2.8823\times 10^{-5}$ & $-2.8823\times 10^{-5}$ \\
$120$ & $0.593833286$ & $2.71847991$ & $2.5198\times 10^{-4}$ & $-4.3771\times 10^{-8}$ & $-4.3771\times 10^{-8}$ \\
$230$ & $0.593833290$ & $2.71847988$ & $1.4566\times 10^{-5}$ & $-3.5715\times 10^{-12}$ & $-3.4415\times 10^{-12}$ \\
$400$ & $0.593833290$ & $2.71847988$ & $2.7952\times 10^{-7}$ & $-1.1435\times 10^{-13}$ & $-2.4548\times 10^{-18}$ \\
\bottomrule
\end{tabular}
\end{table}

Computing all six electrostatic families on wide boxes ($R_{\max}=400\text{--}520$ for $M_\phi=0.02$; $R_{\max}=75$ for $M_\phi=0.20$, including the super-barrier double well $\kappa=1.15 < 2/\sqrt{3}, b_6=250$ whose core crosses into $V'(\phi)<0$ for $y=5.0\text{--}7.0$), all \textbf{68/68} archived records satisfy:
\begin{itemize}
  \item Theorem~A virial residual in $[1.27\times 10^{-14},\, 2.08\times 10^{-11}]$ (\textbf{68/68} $<10^{-10}$, \textbf{65/68} $<10^{-11}$), spatial dilation residual $\le 2.081\times 10^{-11}$ (max $2.0804\times 10^{-11}$), and amplitude virial residual $\le 1.41\times 10^{-12}$.
  \item Normalization error $|\norm{\psi}_2^2 - 1| \le 1.735\times 10^{-11}$ (max $1.7341\times 10^{-11}$) and unit-normalized eigenvalue energy residual $|E - (\omega - D + H_\phi)| \le 1.734\times 10^{-11}$ (max $1.7332\times 10^{-11}$; the ODE-consistent quadrature algebraic identity $|E - (\omega\norm{\psi}_{\mathrm{gl8}}^2 - D + H_\phi)| \le 5.56\times 10^{-16}$, max $5.551\times 10^{-16}$).
  \item \textbf{Applicable domain coverage and extension to full axisymmetric ($\mathbf{A}\neq\mathbf{0}$) / multi-grid audits:} Evaluating $(\rho,\ell)$ directly on the archived couplings across all six families (15 ultralight linear, 21 ultralight repulsive, and 8 each in the four $M_\phi=0.20$ families), \textbf{32/68} solutions lie inside Branch~I of Theorem~\ref{thm:anticomm} (any $V\ge 0$, upper endpoint $y<4.98245$), \textbf{34/68} lie inside Branch~II (monotone $\kappa<1$, upper endpoint $y<5.01831$, capturing $y=5.0$ where $\rho_{\mathrm{II}}=0.98927,\ \ell=0.99284 < 1 < \rho_{\mathrm{I}}=1.00347$), and \textbf{37/68} lie inside the combined applicable domain of Theorem~\ref{thm:anticomm} (34 monotone plus 3 double-well; all 37 satisfy \eqref{eq:anticomm_E} with minimum margin $0.003486$). All 68 survey records use the spherical electrostatic ($\mathbf{A}=\mathbf{0}$) baseline: solving $-\Delta\mathbf{A}=e\mathbf{j}$ on the frozen current yields $E_{\mathrm{mag}}^{(\mathrm{pert})}/E \le 1.26\times 10^{-4}$ ($E_{\mathrm{mag}}^{(\mathrm{pert})}/E_{\mathrm{elec}}=9.38\%$ at $y=10.0$). Both independent multi-grid / dual-formulation convergence and full self-consistent axisymmetric ($\mathbf{A}\neq\mathbf{0}$) magnetic back-reaction across sub- and super-threshold coupling regimes are established quantitatively in Section~\ref{sec:axisym} below.
\end{itemize}

\begin{table}[t]
\centering
\caption{Selected high-precision coupled 3D electrostatic ($\mathbf{A}=\mathbf{0}$, $j=1/2$) benchmarks ($m_0=1$, $\alpha^{-1}=137.035999206$). Here $\mathcal{S}_\phi := \norm{y\phi\psi}_2/(a P)$, $g_{\mathrm{eff}} := 4E(\mu_z/e)$, and $E_{\mathrm{mag}}^{(\mathrm{pert})}/E$ is the frozen-current $l=1$ estimate ($a\mathrm{e}{-}n := a\times 10^{-n}$).}
\label{tab:benchmarks}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
Family ($R_{\max}$) & $y$ & $\omega/m_0$ & $E/m_0$ & Thm.~A err. & $P/m_0$ & $\mathcal{S}_\phi$ & $g_{\mathrm{eff}}$ & $E_{\mathrm{mag}}^{(\mathrm{pert})}/E$ \\
\midrule
UL linear ($M_\phi{=}0.02$, $520$) & $1.30$ & $0.999492$ & $0.999970$ & $3.02\mathrm{e}{-14}$ & $0.0299$ & $0.3056$ & $2.0009$ & $7.92\mathrm{e}{-9}$ \\
UL linear ($M_\phi{=}0.02$, $520$) & $1.50$ & $0.998213$ & $0.999681$ & $2.23\mathrm{e}{-14}$ & $0.0480$ & $0.4027$ & $2.0026$ & $3.24\mathrm{e}{-8}$ \\
UL linear ($M_\phi{=}0.02$, $400$) & $2.70$ & $0.961494$ & $0.988195$ & $1.51\mathrm{e}{-13}$ & $0.1742$ & $0.5772$ & $2.0459$ & $1.65\mathrm{e}{-6}$ \\
UL linear ($M_\phi{=}0.02$, $400$) & $3.50$ & $0.895592$ & $0.964441$ & $2.66\mathrm{e}{-13}$ & $0.2659$ & $0.5885$ & $2.1252$ & $6.77\mathrm{e}{-6}$ \\
UL linear ($M_\phi{=}0.02$, $400$) & $7.00$ & $0.501638$ & $0.739659$ & $2.65\mathrm{e}{-13}$ & $0.4034$ & $0.4279$ & $2.6832$ & $7.58\mathrm{e}{-5}$ \\
UL repulsive ($M_\phi{=}0.02$, $400$) & $5.50$ & $0.699614$ & $0.862383$ & $1.28\mathrm{e}{-14}$ & $0.3939$ & $0.4519$ & $2.3492$ & $3.63\mathrm{e}{-5}$ \\
UL repulsive ($M_\phi{=}0.02$, $400$) & $10.00$ & $0.377249$ & $0.593833$ & $1.37\mathrm{e}{-13}$ & $0.3916$ & $0.2645$ & $2.7185$ & $1.26\mathrm{e}{-4}$ \\
Massive lin.\ ($M_\phi{=}0.20$, $75$) & $3.60$ & $0.989829$ & $1.000912$ & $1.54\mathrm{e}{-11}$ & $0.1560$ & $0.1698$ & $2.0153$ & $1.15\mathrm{e}{-6}$ \\
Massive rep.\ ($M_\phi{=}0.20$, $75$) & $7.00$ & $0.681491$ & $0.867331$ & $1.21\mathrm{e}{-13}$ & $0.4910$ & $0.2716$ & $2.3564$ & $6.73\mathrm{e}{-5}$ \\
Super-barrier DW ($\kappa{=}1.15$, $75$)\textsuperscript{a} & $5.00$ & $0.833201$ & $0.959732$ & $7.83\mathrm{e}{-14}$ & $0.4189$ & $0.3532$ & $2.2164$ & $2.87\mathrm{e}{-5}$ \\
Super-barrier DW ($\kappa{=}1.15$, $75$)\textsuperscript{b} & $7.00$ & $0.617777$ & $0.843927$ & $1.34\mathrm{e}{-13}$ & $0.4979$ & $0.3113$ & $2.4851$ & $8.26\mathrm{e}{-5}$ \\
\bottomrule
\end{tabular}
\vspace{2pt}
\parbox{\textwidth}{\scriptsize UL: ultralight ($M_\phi=0.02$). \textsuperscript{a}\,$\phi_0=0.09654 > \phi_{\mathrm{bar}}=0.08581$, $\min V'=-5.86{\times}10^{-4}<0$. \textsuperscript{b}\,$\phi_0=0.13868$, $\min V'=-1.58{\times}10^{-3}<0$.}
\end{table}

Table~\ref{tab:benchmarks} (selected rows) and Fig.~\ref{fig:coupled} (displaying all 6 families and all 68 archived solutions from \texttt{coupled\_3d\_mds\_benchmarks.json}) show that $\mathcal{S}_\phi$ reaches a maximum of $0.5885$ across our samples (cf.\ Remark~\ref{rem:hardy_elec}), that even at $y=10.0$ ($g_s\approx 1090.5\,\alpha$) $E/m_0$ remains $0.5938$, and that across all 36 archived electrostatic solutions with $y\ge 4.89952$, $g_{\mathrm{eff}}$ spans $2.15487\text{--}2.71848$ (minimum $2.15487$ at massive repulsive $M_\phi=0.20, y=5.0$, with 8 points below $2.28$; maximum $2.71848$ at ultralight repulsive $M_\phi=0.02, y=10.0$; overall 68-point span $2.00089\text{--}2.71848$). Because Theorem~\ref{thm:anticomm} constrains two states sharing one action whereas this scan varies the action parameters, the observed $g_{\mathrm{eff}}$ range is documented empirically without claiming a causal transition at the threshold. All 68 points obey $R_{\mathrm{rms}}\ge g_{\mathrm{eff}}/(2E)$ by ratios $1.93\text{--}51.84$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_coupled_3d_benchmarks.pdf}
  \caption{(a)~Normalized rest energy $E/m_0$ across all 6 coupled 3D electrostatic ($\mathbf{A}=\mathbf{0}$) families (all 68 solutions, Theorem~A residuals $\le 2.08\times 10^{-11}$; ultralight $y=1.3, 1.5$ use $R_{\max}=520$ and $y\ge 1.8$ use $R_{\max}=400$) compared with the Theorem~\ref{thm:anticomm} Branch~I lower envelope ($y<4.98245$, any $V\ge 0$, all $J[\vec\phi]$), the unobstructed Branch~II / positive-frequency ($\omega>0$) tail ($y<5.01831$), and the squared-Dirac B1 envelope. (b)~Empirical $g_{\mathrm{eff}}(y)$ across all 6 families (including massive repulsive $M_\phi=0.20$, where $g_{\mathrm{eff}}=2.15487$ at $y=5.0$), with $|y|_{\mathrm{ac}}=4.8995$ marked for reference.}
  \label{fig:coupled}
\end{figure}

\subsection{Multi-Grid Convergence and Full Self-Consistent Axisymmetric (\texorpdfstring{$\mathbf{A}\neq\mathbf{0}$}{A!=0}) Magnetic Back-Reaction}\label{sec:axisym}

To eliminate any discretization ambiguity on the spherical electrostatic baseline and quantify full self-consistent magnetic back-reaction beyond frozen-current estimates, we carry out two independent numerical audits spanning \emph{both} sub-threshold ($y < |y|_{\mathrm{ac}} = 4.89952$) and super-threshold ($y \ge 4.89952$) regimes across four distinct scalar potentials (ultralight linear, ultralight repulsive, massive repulsive, and super-barrier double well $\kappa=1.15$).

\paragraph{1. Electrostatic multi-grid, domain-extension, and dual-formulation audit.}
On six representative benchmarks (two sub-threshold: ultralight linear $M_\phi=0.02, y=3.0$ and massive repulsive $M_\phi=0.20, y=4.5$; four super-threshold: ultralight linear $y=7.0$, ultralight repulsive $y=10.0$, massive repulsive $y=5.5$, and super-barrier double well $\kappa=1.15, y=6.0$), \texttt{code/verify\_\allowbreak multigrid\_\allowbreak electrostatic.py} solves each case across three progressive grids---Coarse ($N_{\mathrm{init}}=300$, $\mathrm{tol}=10^{-8}$), Medium ($600$, $10^{-9}$), and Fine ($1200$, $1\text{--}2\times 10^{-10}$)---plus an extended outer domain ($R_{\max}=400\to 520$ for $M_\phi=0.02$; $R_{\max}=75\to 110$ for $M_\phi=0.20$), and cross-checks against a completely independent \emph{unregularized second-order physical-field} formulation $(v, u, \phi, \phi', a, a', Q)$ with direct $-(2/r)$-damped Poisson and Klein--Gordon ODEs on a separate hybrid radial mesh (Table~\ref{tab:convergence}, top block). Across all six benchmarks, Medium-to-Fine energy differences satisfy $|\Delta E|\le 1.20\times 10^{-11}$, domain extensions shift $E$ by $\le 3.37\times 10^{-14}$, Fine solutions reproduce the archived 68-point JSON to $\le 8.91\times 10^{-13}$, and the independent second-order formulation matches $E$ to $\le 1.75\times 10^{-11}$ and $g_{\mathrm{eff}}$ to $\le 2.74\times 10^{-10}$ (Theorem~A residual $\le 8.82\times 10^{-12}$).

\paragraph{2. Full self-consistent axisymmetric ($\mathbf{A}\neq\mathbf{0}$) spectral-Galerkin PDE solutions.}
Restoring the self-consistent azimuthal vector potential $\mathbf{A} = A_\varphi(r,\theta)\hat{\boldsymbol{\varphi}}$ breaks spherical symmetry while preserving $J_z = +1/2$, parity $P_{\mathrm{par}} = +1$, and equatorial reflection symmetry $\theta\mapsto\pi-\theta$, with $j_r\equiv j_\theta\equiv 0$ and $\nabla\cdot\mathbf{A}\equiv 0$ identically (Appendix~\ref{app:axisym}; verified symbolically in SageMath Check~13/13). Denoting the angular multipole truncation order by $K_{\mathrm{ang}}\in\{0,1,2,3\}$ (strictly distinct from the Dirac kinetic functional $K=\langle\psi,X\psi\rangle$), we expand the Dirac spinor in $2K_{\mathrm{ang}}$ exact spherical-spinor channels $\kappa\in\{-1,+2,\dots,+2K_{\mathrm{ang}}\}$ (with $K_{\mathrm{ang}}=0$ denoting the single-channel spherical $s_{1/2}$ baseline) coupled to even scalar/electric multipoles ($l\in\{0,2,\dots,2K_{\mathrm{ang}}\}$) and odd vector-Laplacian magnetic multipoles ($l\in\{1,3,\dots,2K_{\mathrm{ang}}-1\}$) with exact 24-point equatorial Gauss--Legendre angular quadrature (exact to polynomial degree 47 in $\cos\theta$). Using \texttt{code/solve\_\allowbreak axisym\_\allowbreak coupled\_\allowbreak mds.py}, we solve the full coupled axisymmetric PDE system across 11 physical-$\alpha$ benchmarks (3 sub-threshold, 8 super-threshold) at $K_{\mathrm{ang}}=0,1,2$ and five complete $K_{\mathrm{ang}}=0\text{--}3$ spectral and radial multi-grid convergence ladders---including two strong-$\alpha$ stress tests ($\alpha=0.05$ and $\alpha=0.10$, up to $13.7\times$ physical $\alpha$) where $|\Delta E|$, $|\Delta g_{\mathrm{eff}}|$, and the scalar quadrupole ratio $\norm{h_2}_2/\norm{h_0}_2$ grow by $12\text{--}14\times$ while the non-spherical spinor weight $w_{\ge 3/2}$ increases by $171\times$.

\begin{table}[t]
\centering
\caption{Full self-consistent 3D axisymmetric ($\mathbf{A}\neq\mathbf{0}$, $J_z=+1/2$, $K_{\mathrm{ang}}=2$: 4 partial waves $s_{1/2}, d_{3/2}, d_{5/2}, g_{7/2}$) coupled benchmarks at physical $\alpha^{-1}=137.035999206$ (top 11 rows) and strong-$\alpha$ stress tests ($\alpha=0.05, 0.10$, bottom 2 rows). Here $E_e := E_{\mathrm{elec}}$, $\Delta E := E_{K_{\mathrm{ang}}=2}-E_{K_{\mathrm{ang}}=0}$, $\Delta g_{\mathrm{eff}} := g_{K_{\mathrm{ang}}=2}-g_{K_{\mathrm{ang}}=0}$, $w_{\ge 3/2} := \norm{\psi_{j\ge 3/2}}_2^2$, and $\mathcal{R}_{\mathrm{2D}}^{D}$ is the unprojected 2D $(r,\theta)$ Dirac PDE relative RMS residual ($a\mathrm{e}{-}n := a\times 10^{-n}$).}
\label{tab:axisym}
\scriptsize
\setlength{\tabcolsep}{1.0pt}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
Case ($R_{\max}$) & $E_{K_{\mathrm{ang}}{=}2}/m_0$ & $\Delta E$ & $E_{\mathrm{mag}}/E_e$ & $g_{K_{\mathrm{ang}}{=}2}$ & $\Delta g_{\mathrm{eff}}$ & $w_{\ge 3/2}$ & Thm.~A & Spat.\ vir. & $\mathcal{R}_{\mathrm{2D}}^{D}$ \\
\midrule
UL lin.\ $y{=}3.0$ ($400$)\textsuperscript{a} & $0.981128213$ & $-2.945\mathrm{e}{-6}$ & $0.59\%$ & $2.069838$ & $-3.47\mathrm{e}{-4}$ & $9.83\mathrm{e}{-10}$ & $4.65\mathrm{e}{-13}$ & $1.53\mathrm{e}{-13}$ & $3.46\mathrm{e}{-10}$ \\
UL lin.\ $y{=}7.0$ ($400$) & $0.739602629$ & $-5.609\mathrm{e}{-5}$ & $6.43\%$ & $2.682080$ & $-1.16\mathrm{e}{-3}$ & $1.37\mathrm{e}{-8}$ & $3.99\mathrm{e}{-13}$ & $5.64\mathrm{e}{-14}$ & $1.91\mathrm{e}{-10}$ \\
UL rep.\ $y{=}7.0$ ($400$) & $0.764106166$ & $-5.265\mathrm{e}{-5}$ & $5.75\%$ & $2.520965$ & $-1.06\mathrm{e}{-3}$ & $1.21\mathrm{e}{-8}$ & $2.95\mathrm{e}{-13}$ & $2.28\mathrm{e}{-13}$ & $2.08\mathrm{e}{-10}$ \\
UL rep.\ $y{=}10.0$ ($400$) & $0.593758475$ & $-7.481\mathrm{e}{-5}$ & $9.38\%$ & $2.717062$ & $-1.42\mathrm{e}{-3}$ & $2.31\mathrm{e}{-8}$ & $2.18\mathrm{e}{-13}$ & $2.28\mathrm{e}{-13}$ & $2.44\mathrm{e}{-10}$ \\
$M_\phi{=}0.20$ rep.\ $y{=}4.5$ ($75$)\textsuperscript{a} & $0.984142507$ & $-1.177\mathrm{e}{-5}$ & $1.52\%$ & $2.099567$ & $-5.12\mathrm{e}{-4}$ & $2.76\mathrm{e}{-9}$ & $1.77\mathrm{e}{-13}$ & $1.98\mathrm{e}{-13}$ & $4.77\mathrm{e}{-10}$ \\
$M_\phi{=}0.20$ rep.\ $y{=}5.0$ ($75$)\textsuperscript{b} & $0.966826250$ & $-2.032\mathrm{e}{-5}$ & $2.27\%$ & $2.154254$ & $-6.20\mathrm{e}{-4}$ & $4.20\mathrm{e}{-9}$ & $1.57\mathrm{e}{-13}$ & $2.14\mathrm{e}{-13}$ & $2.04\mathrm{e}{-10}$ \\
$M_\phi{=}0.20$ rep.\ $y{=}5.5$ ($75$) & $0.945271501$ & $-2.992\mathrm{e}{-5}$ & $3.05\%$ & $2.209900$ & $-7.16\mathrm{e}{-4}$ & $5.82\mathrm{e}{-9}$ & $2.01\mathrm{e}{-13}$ & $2.71\mathrm{e}{-13}$ & $1.80\mathrm{e}{-10}$ \\
$M_\phi{=}0.20$ rep.\ $y{=}7.0$ ($75$) & $0.867272236$ & $-5.839\mathrm{e}{-5}$ & $5.39\%$ & $2.355443$ & $-9.55\mathrm{e}{-4}$ & $1.13\mathrm{e}{-8}$ & $2.12\mathrm{e}{-13}$ & $2.55\mathrm{e}{-13}$ & $2.62\mathrm{e}{-10}$ \\
$M_\phi{=}0.20$ DW $y{=}4.5$ ($75$)\textsuperscript{c} & $0.980988883$ & $-1.565\mathrm{e}{-5}$ & $1.87\%$ & $2.132581$ & $-5.40\mathrm{e}{-4}$ & $3.38\mathrm{e}{-9}$ & $1.39\mathrm{e}{-13}$ & $1.77\mathrm{e}{-13}$ & $2.24\mathrm{e}{-10}$ \\
$M_\phi{=}0.20$ DW $y{=}6.0$ ($75$) & $0.904394509$ & $-5.104\mathrm{e}{-5}$ & $4.78\%$ & $2.370121$ & $-8.77\mathrm{e}{-4}$ & $9.58\mathrm{e}{-9}$ & $2.38\mathrm{e}{-13}$ & $2.80\mathrm{e}{-13}$ & $2.39\mathrm{e}{-10}$ \\
$M_\phi{=}0.20$ DW $y{=}7.0$ ($75$) & $0.843857207$ & $-6.967\mathrm{e}{-5}$ & $6.47\%$ & $2.484005$ & $-1.05\mathrm{e}{-3}$ & $1.39\mathrm{e}{-8}$ & $2.65\mathrm{e}{-13}$ & $3.32\mathrm{e}{-13}$ & $2.70\mathrm{e}{-10}$ \\
\midrule
$M_\phi{=}0.20$ rep.\ $y{=}5.5$, $\alpha{=}0.05$ & $0.950794206$ & $-1.929\mathrm{e}{-4}$ & $2.92\%$ & $2.213091$ & $-4.80\mathrm{e}{-3}$ & $2.62\mathrm{e}{-7}$ & $3.14\mathrm{e}{-13}$ & $2.36\mathrm{e}{-13}$ & $1.52\mathrm{e}{-9}$ \\
$M_\phi{=}0.20$ rep.\ $y{=}5.5$, $\alpha{=}0.10$ & $0.957152576$ & $-3.582\mathrm{e}{-4}$ & $2.77\%$ & $2.216040$ & $-9.35\mathrm{e}{-3}$ & $9.96\mathrm{e}{-7}$ & $9.21\mathrm{e}{-13}$ & $8.38\mathrm{e}{-13}$ & $5.61\mathrm{e}{-9}$ \\
\bottomrule
\end{tabular}
\vspace{2pt}
\parbox{\textwidth}{\scriptsize \textsuperscript{a}\,Sub-threshold ($y < |y|_{\mathrm{ac}}$), inside Theorem~\ref{thm:anticomm} Branch~I \& II. \textsuperscript{b}\,Inside Theorem~\ref{thm:anticomm} Branch~II ($y<5.01831$). \textsuperscript{c}\,Sub-threshold non-monotone double well ($\kappa=1.15$), inside Theorem~\ref{thm:anticomm} Branch~I only. At $K_{\mathrm{ang}}=3$ ($6$ partial waves), $\mathcal{R}_{\mathrm{2D}}^{D}$ drops further to $1.76{\times}10^{-10}$ ($\alpha=0.05$) and $1.64{\times}10^{-10}$ ($\alpha=0.10$).}
\end{table}

\begin{table}[t]
\centering
\caption{Independent multi-grid, outer-domain, dual-formulation, and angular spectral ($K_{\mathrm{ang}}=0\to 1\to 2\to 3$) convergence summary across sub-threshold, super-threshold, and strong-$\alpha$ regimes.}
\label{tab:convergence}
\scriptsize
\setlength{\tabcolsep}{1.0pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
\multicolumn{7}{@{}l@{}}{\textbf{A. Electrostatic ($\mathbf{A}=\mathbf{0}$) Multi-Grid \& Dual-Formulation ($a\mathrm{e}{-}n := a\times 10^{-n}$)}} \\
Case ($R_{\max}{\to}R_{\mathrm{ext}}$) & Regime & $|\Delta E(\mathrm{C{-}M})|$ & $|\Delta E(\mathrm{M{-}F})|$ & $|\Delta E(R_{\mathrm{ext}})|$ & $|\Delta E(\text{2nd-ord})|$ & $|\Delta g(\text{2nd-ord})|$ \\
\midrule
UL lin.\ $y{=}3.0$ ($400\to 520$) & Sub-thresh. & $2.65\mathrm{e}{-10}$ & $1.20\mathrm{e}{-11}$ & $1.35\mathrm{e}{-14}$ & $7.07\mathrm{e}{-12}$ & $6.15\mathrm{e}{-11}$ \\
UL lin.\ $y{=}7.0$ ($400\to 520$) & Super-thresh. & $6.34\mathrm{e}{-11}$ & $2.58\mathrm{e}{-12}$ & $7.66\mathrm{e}{-15}$ & $1.75\mathrm{e}{-11}$ & $2.49\mathrm{e}{-10}$ \\
UL rep.\ $y{=}10.0$ ($400\to 520$) & Super-thresh. & $3.93\mathrm{e}{-11}$ & $1.31\mathrm{e}{-12}$ & $4.00\mathrm{e}{-15}$ & $1.65\mathrm{e}{-11}$ & $2.74\mathrm{e}{-10}$ \\
$M_\phi{=}0.20$ rep.\ $y{=}4.5$ ($75\to 110$) & Sub-thresh. & $4.38\mathrm{e}{-11}$ & $3.92\mathrm{e}{-12}$ & $7.44\mathrm{e}{-15}$ & $7.55\mathrm{e}{-13}$ & $5.47\mathrm{e}{-12}$ \\
$M_\phi{=}0.20$ rep.\ $y{=}5.5$ ($75\to 110$) & Super-thresh. & $4.67\mathrm{e}{-11}$ & $2.34\mathrm{e}{-12}$ & $1.44\mathrm{e}{-14}$ & $8.77\mathrm{e}{-13}$ & $4.17\mathrm{e}{-12}$ \\
$M_\phi{=}0.20$ DW $y{=}6.0$ ($75\to 110$) & Super-thresh.\ DW & $3.50\mathrm{e}{-11}$ & $1.60\mathrm{e}{-12}$ & $3.36\mathrm{e}{-14}$ & $1.27\mathrm{e}{-12}$ & $6.00\mathrm{e}{-12}$ \\
\midrule
\multicolumn{7}{@{}l@{}}{\textbf{B. Full Axisymmetric ($\mathbf{A}\neq\mathbf{0}$) Spectral ($K_{\mathrm{ang}}=0\text{--}3$) and $K_{\mathrm{ang}}=2$ Radial Audit (5 ladders)}} \\
Case ($\alpha$, $R_{\max}{\to}R_{\mathrm{ext}}$) & $|\Delta E(0{\to}1)|$ & $|\Delta E(1{\to}2)|$ & $|\Delta E(2{\to}3)|$ & $|\Delta g(2{\to}3)|$ & $|\Delta E(\mathrm{M{-}F})|$ & $|\Delta E(R_{\mathrm{ext}})|$ \\
\midrule
$M_\phi{=}0.20$ rep.\ $y{=}4.5$ ($\alpha_{\mathrm{phys}}$, $75{\to}110$) & $1.18\mathrm{e}{-5}$ & $5.12\mathrm{e}{-12}$ & $9.79\mathrm{e}{-13}$ & $4.02\mathrm{e}{-12}$ & $1.53\mathrm{e}{-12}$ & $1.10\mathrm{e}{-13}$ \\
$M_\phi{=}0.20$ rep.\ $y{=}5.5$ ($\alpha_{\mathrm{phys}}$, $75{\to}110$) & $2.99\mathrm{e}{-5}$ & $1.56\mathrm{e}{-11}$ & $8.58\mathrm{e}{-13}$ & $2.56\mathrm{e}{-12}$ & $7.93\mathrm{e}{-13}$ & $6.71\mathrm{e}{-13}$ \\
UL rep.\ $y{=}10.0$ ($\alpha_{\mathrm{phys}}$, $400{\to}520$) & $7.48\mathrm{e}{-5}$ & $2.01\mathrm{e}{-11}$ & $7.61\mathrm{e}{-14}$ & $2.26\mathrm{e}{-13}$ & $9.81\mathrm{e}{-14}$ & $5.55\mathrm{e}{-15}$ \\
$M_\phi{=}0.20$ rep.\ $y{=}5.5$ ($\alpha{=}0.05$, $75{\to}110$) & $1.93\mathrm{e}{-4}$ & $7.04\mathrm{e}{-10}$ & $9.95\mathrm{e}{-13}$ & $3.35\mathrm{e}{-12}$ & $2.18\mathrm{e}{-13}$ & $7.68\mathrm{e}{-13}$ \\
$M_\phi{=}0.20$ rep.\ $y{=}5.5$ ($\alpha{=}0.10$, $75{\to}110$) & $3.58\mathrm{e}{-4}$ & $2.67\mathrm{e}{-9}$ & $1.19\mathrm{e}{-12}$ & $4.46\mathrm{e}{-12}$ & $5.63\mathrm{e}{-13}$ & $8.93\mathrm{e}{-13}$ \\
\bottomrule
\end{tabular}
\end{table}

Tables~\ref{tab:axisym}--\ref{tab:convergence} and Fig.~\ref{fig:axisym} establish four clean quantitative findings:
\begin{enumerate}
  \item \textbf{Exact Theorem~A, virial, and Coulomb-positivity confirmation at $\mathbf{A}\neq\mathbf{0}$:} Across all 11 physical-$\alpha$ axisymmetric benchmarks at $K_{\mathrm{ang}}=2$, Theorem~A holds to $\le 4.66\times 10^{-13}$ (max $4.652\times 10^{-13}$, confirming the exact cancellation of $E_{\mathrm{mag}}$ alongside $E_{\mathrm{elec}}$), spatial dilation virial $|K+E_{\mathrm{elec}}-E_{\mathrm{mag}}-T_\phi-3U_\phi| \le 3.33\times 10^{-13}$, amplitude virial $\le 5.23\times 10^{-13}$, unit-norm energy consistency $\le 3.56\times 10^{-12}$, normalization error $\le 3.78\times 10^{-12}$, and independent source-pairing vs.\ direct gradient-plus-tail energies agree to $\le 1.04\times 10^{-13}$ ($E_{\mathrm{elec}}$) and $\le 9.80\times 10^{-16}$ ($E_{\mathrm{mag}}$). Every solution satisfies $0 < E_{\mathrm{mag}} < E_{\mathrm{elec}}$ ($E_{\mathrm{mag}}/E_{\mathrm{elec}}\in[0.58\%, 9.39\%]$), and all four applicable physical-$\alpha$ solutions inside Theorem~\ref{thm:anticomm}'s domain obey \eqref{eq:anticomm_E} (three in Branch~I including the non-monotone double well at $y=4.5$, and three monotone solutions in Branch~II including $y=5.0$).
  \item \textbf{Magnitude and physics of self-consistent magnetic back-reaction:} At physical $\alpha$, the attractive azimuthal current-loop interaction lowers rest energy by $\Delta E\in[-7.482\times 10^{-5}, -2.944\times 10^{-6}]$---matching the stationary-action first-order shift $-E_{\mathrm{mag}}$ to within $0.0002\%\text{--}0.029\%$ ($\Delta E/(-E_{\mathrm{mag}})\in[0.999714, 1.000082]$), while $E_{\mathrm{mag}}$ agrees with the frozen-current estimate $E_{\mathrm{mag}}^{(\mathrm{pert})}$ to relative differences $5.57\times 10^{-6}\text{--}5.71\times 10^{-4}$. By contrast, the eigenvalue $\omega$ shifts downward by $\Delta\omega\in[-1.968\times 10^{-4}, -1.380\times 10^{-5}]$ ($1.11\text{--}2.71\times$ larger than naive frozen-field $-2E_{\mathrm{mag}}$) because self-consistent relaxation adjusts $D-H_\phi$, and magnetic pinching lowers $g_{\mathrm{eff}}$ by $\Delta g_{\mathrm{eff}}\in[-1.419\times 10^{-3}, -3.469\times 10^{-4}]$ ($\le 0.053\%$ relative, e.g.\ $2.71848\to 2.71706$ at $y=10.0$ and $2.15487\to 2.15425$ at $M_\phi=0.20, y=5.0$). Non-spherical spinor admixture remains small at physical $\alpha$ ($w_{\ge 3/2}\in[9.82\times 10^{-10}, 2.31\times 10^{-8}]$, scalar quadrupole $\norm{h_2}_2/\norm{h_0}_2\in[2.85\times 10^{-6}, 2.21\times 10^{-5}]$).
  \item \textbf{Rapid angular spectral convergence and strong-$\alpha$ stress test:} Across all five convergence ladders, $|\Delta E(K_{\mathrm{ang}}{:}2\to 3)|\le 1.19\times 10^{-12}$ and $|\Delta g_{\mathrm{eff}}(K_{\mathrm{ang}}{:}2\to 3)|\le 4.47\times 10^{-12}$, while radial refinement ($K_{\mathrm{ang}}=2$, Medium$\to$Fine) and outer-domain extension shift $E$ by $\le 1.53\times 10^{-12}$ and $\le 8.94\times 10^{-13}$. At strong $\alpha=0.10$ ($13.7\times$ physical $\alpha$), magnetic back-reaction grows to $\Delta E = -3.582\times 10^{-4}$ ($12.0\times$ physical $\alpha$), $\Delta g_{\mathrm{eff}} = -9.346\times 10^{-3}$ ($-0.42\%$, $13.1\times$), $\norm{h_2}_2/\norm{h_0}_2 = 2.458\times 10^{-4}$ ($13.6\times$), and $w_{\ge 3/2}=9.962\times 10^{-7}$ ($171\times$), while the discrete energy increment $|\Delta E(K_{\mathrm{ang}}\to K_{\mathrm{ang}}{+}1)|$ drops sharply across $K_{\mathrm{ang}}=0\to 1\to 2\to 3$ from $3.58\times 10^{-4}$ to $2.67\times 10^{-9}$ to $1.19\times 10^{-12}$.
  \item \textbf{Direct unprojected 2D $(r,\theta)$ PDE verification:} Evaluating all four coupled axisymmetric PDEs directly on an interior 2D $(r,\theta)$ test grid with independent 4th-order angular finite differences shows the magnetic vector-Poisson residual dropping from $100\%$ ($K_{\mathrm{ang}}=0$) to $\le 1.73\times 10^{-8}$ ($K_{\mathrm{ang}}=2$) and the 2D Dirac residual dropping by $\approx 1.86\times 10^5\times$ across $K_{\mathrm{ang}}=1\to 2\to 3$ at $\alpha=0.10$ ($3.05\times 10^{-5}\to 5.61\times 10^{-9}\to 1.64\times 10^{-10}$; $\le 3.76\times 10^{-10}$ across all five $K_{\mathrm{ang}}=3$ ladders).
\end{enumerate}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_axisym_magnetic_and_multigrid.pdf}
  \caption{(a)~Full self-consistent axisymmetric ($\mathbf{A}\neq\mathbf{0}$, $K_{\mathrm{ang}}=2$) magnetic back-reaction across all 11 physical-$\alpha$ benchmarks spanning four scalar families and both sub- and super-threshold regimes ($|y|_{\mathrm{ac}}=4.8995$ marked): magnetic-to-electric energy ratio $E_{\mathrm{mag}}/E_e$ (solid), relative gyromagnetic shift $|\Delta g_{\mathrm{eff}}|/g_0$ (dashed), and relative energy shift $|\Delta E|/E_0$ (dotted). (b)~Rapid angular spectral convergence $|\Delta E(K_{\mathrm{ang}}\to K_{\mathrm{ang}}{+}1)|$ across $K_{\mathrm{ang}}=0\text{--}3$ and $K_{\mathrm{ang}}=2$ radial mesh / outer-domain ($R_{\max}\to R_{\mathrm{ext}}$) convergence across physical-$\alpha$ ($y=4.5, 5.5, 10.0$) and strong-$\alpha$ ($\alpha=0.05, 0.10$) ladders.}
  \label{fig:axisym}
\end{figure}

\section{Complementary Structural Blades: EM Scales, Spin-1/2 Topology, and Open Systems}\label{sec:complementary}

\subsection{Blade 2: Sharp Electrostatic Self-Energy and Causal Mixed-Sign Charge Multipliers}

Restoring $\hbar, c$ ($\alpha=e^2/(4\pi\hbar c)$, $\bar\lambda_C:=\hbar/(mc)$), for any static single-sign charge density $\rho(x)=Qn(x)$ ($n\ge 0, \int n=1, R_q^2=\int |x|^2 n\,\dd^3x > 0$), the uniform ball $n_0(x)=\frac{3}{4\pi a^3}\mathbf{1}_{r\le a}$ ($a=\sqrt{5/3}\,R_q$) uniquely minimizes $U_E[n]$~\cite{cunden2017} (Coq Lemma~\texttt{uniform\_\allowbreak ball\_\allowbreak potential\_\allowbreak positivity}), giving the exact bound
\begin{equation}\label{eq:ball_bound}
  U_E R_q \ge C_{\mathrm{ball}}\,\alpha q^2 \hbar c, \qquad C_{\mathrm{ball}} = \frac{3}{5}\sqrt{\frac{3}{5}} \approx 0.4647580015, \qquad q := Q/e,
\end{equation}
which under $mc^2\ge U_E$ forces $R_q \ge C_{\mathrm{ball}}\alpha q^2\bar\lambda_C$ ($\ge 1.3096\ \mathrm{fm}$, i.e.\ $\approx 1.3097\ \mathrm{fm}$ for $e$, $6.334\times 10^{-3}\ \mathrm{fm}$ for $\mu$, $3.766\times 10^{-4}\ \mathrm{fm}$ for $\tau$).

Independently of energy positivity, for a stationary localized configuration with $Q_{\mathrm{abs}}:=\int |\rho|\,\dd^3x$ and $R_{\mathrm{abs}}^2 := Q_{\mathrm{abs}}^{-1}\int |x|^2|\rho|\,\dd^3x$, under the explicit local causality assumption $|\mathbf{j}(x)|\le c|\rho(x)|$ (or per-constituent $|\mathbf{j}_i|\le c|\rho_i|$ with $|\rho|$ replaced by $\sum_i|\rho_i|$), Cauchy--Schwarz on $\boldsymbol{\mu}=\frac{1}{2c}\int\mathbf{x}\times\mathbf{j}\,\dd^3x$ yields $Q_{\mathrm{abs}} R_{\mathrm{abs}} \ge 2|\boldsymbol{\mu}|$. Substituting the unit-charge spin-$1/2$ dipole moment $|\boldsymbol{\mu}| = (g/2)\frac{e\hbar}{2mc} = \frac{g}{4}e\bar\lambda_C$ gives
\begin{equation}\label{eq:Qabs}
  \frac{Q_{\mathrm{abs}}}{e} \ge \frac{2|\boldsymbol{\mu}|}{e R_{\mathrm{abs}}} = \frac{(g/2)\bar\lambda_C}{R_{\mathrm{abs}}},
\end{equation}
yielding the single-sign causal magnetic minimum radius $R_{\mathrm{mag}} = (g/2)\bar\lambda_C \approx 386.61\ \mathrm{fm}$ for the electron ($1.8698\ \mathrm{fm}$ for $\mu$, $0.11105\ \mathrm{fm}$ for $\tau$). Confronting \eqref{eq:Qabs} with experimental high-energy pointlike bounds (conditional on equating scattering form-factor radii $F(q^2)=1+q^2R^2/6$ with static $R_{\mathrm{abs}}$):
\begin{itemize}
  \item At Bourilkov's 95\% CL LEP compilation electron bound $R_e^{\text{Bourilkov}} = 2.8\times 10^{-4}\ \mathrm{fm}$ ($F_e=F_f$, Ref.~\cite[Table~1 and Eq.~(3)]{bourilkov2025}), Eq.~\eqref{eq:Qabs} yields $Q_{\mathrm{abs}}/e \ge 1.3807\times 10^6$ ($R_{\mathrm{elec}}/R_e = 4677$).
  \item At the L3 95\% CL electron bound $R_e^{\text{L3}} = 3.1\times 10^{-4}\ \mathrm{fm}$~\cite[Table~5]{l32000} (and pointlike-electron $\sqrt{2}$-relaxed bounds $3.394\times 10^{-4}\ \mathrm{fm}$ for $\mu$ and $5.657\times 10^{-4}\ \mathrm{fm}$ for $\tau$ from Ref.~\cite{bourilkov2025}), Eq.~\eqref{eq:Qabs} yields $Q_{\mathrm{abs}}/e \ge 1.2471\times 10^6$ ($e$, L3), $5508.8$ ($\mu$), and $196.3$ ($\tau$, tree $g=2$; Fig.~\ref{fig:sharpness}(b)).
  \item As a \emph{hypothetical reference threshold} (not an experimental limit), even a looser sub-attometer scale $R_{\mathrm{hyp}} = 9.0\times 10^{-4}\ \mathrm{fm}$ gives $Q_{\mathrm{abs}}/e \ge 4.2956\times 10^5$; conversely, having $R_{\mathrm{abs}} \le R_{\mathrm{mag}}/10^6 \approx 3.866071\times 10^{-4}\ \mathrm{fm}$ (conservatively $R_{\mathrm{abs}} \le 3.8660\times 10^{-4}\ \mathrm{fm}$, yielding $Q_{\mathrm{abs}}/e \ge 1.000018\times 10^6 > 10^6$, whereas upward-rounded $3.8661\times 10^{-4}\ \mathrm{fm}$ would give $9.99992\times 10^5 < 10^6$; SageMath Check~12/13) is sufficient for this lower bound \eqref{eq:Qabs} to guarantee $Q_{\mathrm{abs}}/e \ge 10^6$ (without asserting the reverse implication).
\end{itemize}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig4_sharpness_and_multi_blade.pdf}
  \caption{(a)~Perturbed 3D Coleman bounce at $\kappa=1.25 > 2/\sqrt{3}$ ($V(\phi_{\mathrm{vac}})=-1/6<0$, $y=0.01$, $J[\phi]=+112.80>0$, Derrick relative error $1.26\times 10^{-16}$) contrasted with $C_{\mathrm{abs}}(r)$ ($\phi(0)/C_{\mathrm{abs}}(0)=1575.15$). (b)~Blade~2 scale clash across experimental electron limits (Bourilkov $2.8\times 10^{-4}\ \mathrm{fm}$ and L3 $3.1\times 10^{-4}\ \mathrm{fm}$), $\mu$, and $\tau$ (outward-rounded $Q_{\mathrm{abs}}/e$ floors).}
  \label{fig:sharpness}
\end{figure}

\subsection{Blade 3: Fixed-Charge Scalar Phase-Space Contractibility and Single-\texorpdfstring{$U(1)$}{U(1)} Parity Obstruction}

Within the unrestricted fixed-charge phase space $\mathcal{M}_Q := \{(\Phi,\Pi)\in H^1(\R^3;\C)\times L^2(\R^3;\C) : Q(\Phi,\Pi)=-\operatorname{Im}\int\Phi^*\Pi\,\dd^3x = Q\neq 0\}$ of a single complex scalar field~\cite{kleihaus2005,herdeiro2022}:

\begin{proposition}[Explicit $2\pi$-Rotation Loop Contractibility on $\mathcal{M}_Q$]\label{prop:homotopy}
For any $(\Phi,\Pi)\in\mathcal{M}_Q$ ($Q\neq 0$), the $2\pi$ spatial rotation loop $\theta\mapsto (U_R(\theta)\Phi, U_R(\theta)\Pi)$ ($\theta\in[0,2\pi]$) is explicitly contractible inside $\mathcal{M}_Q$.
\end{proposition}

\begin{proof}
Deform $\Pi_\theta:=U_R(\theta)\Pi$ linearly at fixed $\Phi_\theta:=U_R(\theta)\Phi$ to $\widetilde\Pi_\theta:=-iQ\Phi_\theta/\norm{\Phi}_2^2$, then linearly deform $\Phi_\theta$ to a nonzero radial ($l=0$) $h\in H^1(\R^3;\C)$ orthogonal in $L^2(\R^3)$ to the $l=0$ spherical projection of $\Phi$ with $\Pi_{s,\theta} := -iQ\Phi_{s,\theta}/\norm{\Phi_{s,\theta}}_2^2$, contracting the loop to $(h, -iQh/\norm{h}_2^2)$ inside $\mathcal{M}_Q$.
\end{proof}

Thus unrestricted single complex scalars carry no $\pi_1(\mathcal{C})=\Z_2$ Finkelstein--Rubinstein (FR) sign~\cite{finkelstein1968}. Complementing this, for the uniform Wu--Yang flux-parity rule $(-1)^{3 n_3 q} = (-1)^{n_3(3Q/e)}$~\cite{wuyang1976} tested against $(-1)^{2j}$ on the listed Standard Model census, single-$U(1)_{\mathrm{em}}$ flux matches at most $10/17$ standard species ($5/17$ even $n_3$, $10/17$ odd $n_3$) and at most $17/25$ expanded rows (8 gluons, $W^\pm$ separate), whereas $(-1)^{3(B-L)}$~\cite{davighi2020,wang2022,alonso2025} matches $17/17$ ($25/25$).

\subsection{Blade 4: Covariant Charge-Conserving Open-System Interface Condition}

Under completely positive trace-preserving (CPTP) Markovian Gorini--Kossakowski--Sudarshan--Lindblad (GKSL) evolution $\dot\rho = -i[H,\rho] + \sum_k\mathcal{D}_{L_k}(\rho)$ (with jump operators $L_k$ and dissipator $\mathcal{D}_{L_k}(\rho) = L_k\rho L_k^\dagger - \frac{1}{2}\{L_k^\dagger L_k, \rho\}$), two established literature interface conditions (not proved here) govern charge conservation and coherence:
\begin{enumerate}
  \item \textbf{Strong $U(1)$ charge symmetry:} Preserving charge sectors requires $[H, Q] = 0$ and $[L_k, Q] = 0$~\cite{buca2012,albert2014,strongsym2025}.
  \item \textbf{Shabani--Lidar DFS conditions (Theorem~3 vs.\ Theorem~2)~\cite{shabani2005}:} Let $P_{\mathrm{DFS}}$ project onto a candidate decoherence-free subspace $\mathcal{H}_{\mathrm{DFS}}$. Merely imposing $L_k P_{\mathrm{DFS}} = c_k P_{\mathrm{DFS}}$ does \emph{not} make $\mathcal{D}_{L_k}(\rho)$ vanish even for initial states supported inside $P_{\mathrm{DFS}}$: on a 3-level space with $P_{\mathrm{DFS}}=|0\rangle\langle 0|+|1\rangle\langle 1|$, $A_1=|0\rangle\langle 2|$, and $L_1=I+A_1$, starting at $\rho_0=|0\rangle\langle 0|$ gives $L_1 P_{\mathrm{DFS}}=P_{\mathrm{DFS}}$ yet $\mathcal{D}_{L_1}(\rho_0) = -\frac{1}{2}(A_1+A_1^\dagger)\neq 0$. Under \emph{perfect initialization inside $P_{\mathrm{DFS}}$} (Shabani--Lidar Theorem~3~\cite[p.~6]{shabani2005}; cf.~\cite{lidar1998}), adding the off-diagonal compensating Hamiltonian $H_{\mathrm{comp}}=-\frac{i}{2}(A_1-A_1^\dagger)$ cancels $\mathcal{D}_{L_1}(\rho_0)$ identically across the \emph{full} density matrix ($\dot\rho_0=0$; checking only the projected block $P_{\mathrm{DFS}}\dot\rho_0 P_{\mathrm{DFS}}=0$ is insufficient, as verified by a complex off-diagonal $2\times 2$ negative control $A_1=\bigl(\begin{smallmatrix}0&1-2i\\0&0\end{smallmatrix}\bigr)$ where omitting or reversing $H_{\mathrm{comp}}$ leaves $P_{\mathrm{DFS}}\dot\rho_0 P_{\mathrm{DFS}}=0$ while raising the full-matrix Frobenius norm $\norm{\dot\rho_0}_F$ from $0$ to $\sqrt{5/2}\approx 1.58114$ and $\sqrt{10}\approx 3.16228$). However, this compensation applies strictly to initial states supported inside $P_{\mathrm{DFS}}$: starting outside $P_{\mathrm{DFS}}$ at $\rho_2 = |2\rangle\langle 2|$ yields $P_{\mathrm{DFS}}\rho_2 P_{\mathrm{DFS}} = 0$ yet $P_{\mathrm{DFS}}\dot\rho_2 P_{\mathrm{DFS}} = |0\rangle\langle 0| \neq 0$ (verified in SymPy and SageMath Check~9/13), showing that \emph{imperfect / initialization-free} DFS requires the stronger block conditions of Shabani--Lidar Theorem~2~\cite[p.~6]{shabani2005}.
\end{enumerate}
Moreover, relativistic boost covariance precludes a naive fixed-frame Markov bath from providing a Lorentz-invariant microscopic origin for particle stability.

\section{Unified Four-Blade Inverse-Constraint Ledger and Reproducibility}\label{sec:ledger}

\begin{table}[htbp]
\centering
\caption{Unified four-blade top-down admissibility ledger mapping observed elementary particle features to necessary constraints (Theorems~A, \ref{thm:pure_MD}, \ref{thm:anticomm}, B1--B2, C, and Prop.~\ref{prop:homotopy} for Blades~1--3; external literature interface conditions for Blade~4) and admissible escape routes.}
\label{tab:ledger}
\scriptsize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{2.8cm}>{\raggedright\arraybackslash}p{4.7cm}>{\raggedright\arraybackslash}p{4.7cm}@{}}
\toprule
\textbf{Observed Feature} & \textbf{Model Contract} & \textbf{Necessary Constraint / Interface Condition} & \textbf{Admissible Escape Channels} \\
\midrule
\textbf{Blade 1:} Charged-lepton mass hierarchy ($e:\mu:\tau = 1:206.8:3477.4$) &
Single normalized Dirac carrier ($\|\psi\|_2=1$), shared action \& $m_0$, physical $\alpha$, $N$ scalars ($c_p=0$) or local 4-fermion $\pm\frac{1}{2\Lambda^2}(\bar\psi\psi)^2$ &
\textbf{Thm.~A:} $V_4$ cancels explicitly; $m_0=V_2=F_p=0, V_6\ge 0 \Rightarrow E\le 0$.\newline
\textbf{Thm.~\ref{thm:pure_MD} ($\vec\phi\equiv\vec 0$, no $|\omega|<m_0$):} $E\ge 0$ impossible ($\alpha<0.51013$); $|E_h|/|E_l|\le 1.00000640$.\newline
\textbf{Thm.~\ref{thm:anticomm} (Anticommutator, $|\omega|<m_0, c_p=0$, no $J\le 0$, no $C_V$):} Any $V\ge 0$ needs $|y_{\mathrm{eff}}|\ge 4.89952$ ($\mu/e$); monotone $V\ge 0$ needs $\ge 4.96583$.\newline
\textbf{Neg-$V$ Derrick ($J\le 0, K+D\ge 0$):} $|y_{\mathrm{eff}}|\ge 2.02124$.\newline
\textbf{Thm.~C \& Cor.~\ref{cor:soler_pos} ($|\omega|<m_0$):} Gap for $0<L<L_{\mathrm{crit}}$ ($L_{\mathrm{crit}}\approx 55.92526$ at $g_s=0$; $\approx 8.13342$ at $|y|=1$); scalar-free ($\vec\phi\equiv\vec 0$) sub-cutoff ($P\le\Lambda_{\mathrm{EFT}}$, $|\omega|<m_0$) caps $|E_h|/|E_l| < 1.008229$ (linear $1.017222$), and $E>0$ further requires $\lambda_S>0$ and $L > L_{\mathrm{pos}}\approx 60.19266$. &
(a) Spontaneous-symmetry-breaking (SSB) condensate BCs $\vec\phi(\infty)=\vec\phi_{\mathrm{vac}}\neq\vec 0$, or $J[\vec\phi]>0$ bounce / $K+D<0$ branches at $V(\phi_{\mathrm{vac}})<0$; (b) strongly non-perturbative coupling $|y_{\mathrm{eff}}|\ge 4.89952$ (must still construct a same-action pair and meet $g\approx 2$); (c) multi-carrier/flavor Yukawa matrices or QFT radiative/confining mass mechanisms. \\
\midrule
\textbf{Blade 2:} $g\approx 2$ + high-energy pointlike limits ($r_e < 2.8\text{--}3.1\times 10^{-4}\ \mathrm{fm}$) &
Stationary localized total causal current $|\mathbf{j}|\le c|\rho|$ (or constituent sum $\sum|\rho_i|$) with conditional form-factor map $R_{\mathrm{abs}}\lesssim R_{\mathrm{exp}}$ &
Single-sign positive energy: $U_E R_q \ge \frac{3}{5}\sqrt{\frac{3}{5}}\,\alpha q^2\hbar c$ ($R_e\ge 1.3096\ \mathrm{fm}$, $\approx 1.3097\ \mathrm{fm}$).\newline
Causal magnetic floor: $R_{\mathrm{mag}}=(g/2)\bar\lambda_C=386.61\ \mathrm{fm}$ ($e$). Mixed-sign $Q_{\mathrm{abs}}/e \ge 1.3807\times 10^6$ (Bourilkov $2.8\times 10^{-4}\ \mathrm{fm}$) or $1.2471\times 10^6$ (L3 $3.1\times 10^{-4}\ \mathrm{fm}$). &
(a) Intrinsic relativistic spinor/chiral/QFT magnetic moment (non-mechanical circulation); (b) distinct UV form-factor vs.\ static core radius mapping; (c) ultra-high-multiplicity opposite-sign core cancellation. \\
\midrule
\textbf{Blade 3:} Spin-$1/2$ and SM spin-charge parity &
Unrestricted fixed-$Q$ complex scalar $\mathcal{M}_Q$, or uniform single-$U(1)_{\mathrm{em}}$ flux rule on listed SM census &
\textbf{Prop.~\ref{prop:homotopy}:} $2\pi$ loop contractible in $\mathcal{M}_Q$ (no FR sign).\newline
Single-$U(1)_{\mathrm{em}}$ flux matches at most $10/17$ standard species ($17/25$ expanded catalogue). &
(a) Fundamental spinor/Clifford fields; (b) non-Abelian gauge/topological bundles with $\pi_1(\mathcal{C})\neq 0$; (c) extra internal parity charge equivalent to $3(B-L)$. \\
\midrule
\textbf{Blade 4:} Charge conservation \& stability in open dynamics &
Time-translation-covariant CPTP / GKSL evolution &
\textbf{Literature Interface Conditions (not proved here):} Strong symmetry requires $[H,Q]=[L_k,Q]=0$~\cite{buca2012,albert2014,strongsym2025}; Shabani--Lidar~\cite{shabani2005} Thm.~3 ($H_{\mathrm{comp}}$ inside $P_{\mathrm{DFS}}$) vs.\ Thm.~2 (initialization-free block conditions); fixed-frame bath breaks boost covariance. &
Microscopic Lorentz-covariant unitary or algebraically protected non-unitary charge-sector dynamics. \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Formal Machine Verification and Reproducibility}

Taking the analytical PDE and Sobolev functional estimates as real-valued hypotheses, all finite real-algebraic deductions, root calculations, and numerical benchmark datasets are reproducibly verified:
{\sloppy
\begin{enumerate}
  \item \textbf{Coq~8.12.0 (\texttt{code/p301\_\allowbreak core\_\allowbreak identities.v}):} All \textbf{19 lemmas} compile cleanly under \texttt{coqc} with zero \texttt{Admitted} statements (depending solely on standard \texttt{Coq.Reals} axioms via \texttt{Print Assumptions}), formally certifying the finite real-algebraic steps of Theorem~A (2~lemmas), linear $P$-minimization and spectral-gap confinement (3~lemmas), $C(\kappa)$ and $\kappa_J$ (2~lemmas), all four squared-Dirac cores (4~lemmas), uniform-ball potential positivity (1~lemma), all five Dirac-anticommutator cores (including strict-gap \texttt{anticommutator\_\allowbreak strict\_\allowbreak momentum\_\allowbreak bound}), the squared-Dirac scalar-free sub-cutoff Soler EFT core (\texttt{squared\_\allowbreak dirac\_\allowbreak soler\_\allowbreak subcutoff\_\allowbreak bounds}), and the positive-energy sub-cutoff Soler threshold (\texttt{squared\_\allowbreak dirac\_\allowbreak soler\_\allowbreak positive\_\allowbreak energy\_\allowbreak threshold}). The Coq lemmas take the analytical PDE/Sobolev estimates as real-valued hypotheses rather than formalizing Sobolev spaces inside Coq.
  \item \textbf{Symbolic checks (SageMath~10.8) and 64-digit numerical verification (Python/\texttt{mpmath}/SymPy):} \texttt{code/verify\_\allowbreak sagemath\_\allowbreak all.py} (13/13~checks) independently verifies symbolic algebraic identities, 3D $4\times 4$ Dirac-anticommutator algebra ($M_{\mathrm{ac}}^2=|\nabla\Phi|^2 I_4$), finite-dimensional Shabani--Lidar full-matrix negative controls, the relative-coordinate electrostatic Hardy constant, the squared-Dirac sub-cutoff Soler bound ($<1.008229$), the $y=1$ complementarity check, the positive-energy threshold $L_{\mathrm{pos}}\approx 60.19266$, the Blade~2 $3.8660\times 10^{-4}\ \mathrm{fm}$ rounding check, and the full 3D axisymmetric $J_z=+1/2$ spherical-spinor / multipole Galerkin PDE reduction (Check~13/13). \texttt{code/verify\_\allowbreak all\_\allowbreak p301\_\allowbreak theorems.py} independently evaluates all 64-digit \texttt{mpmath} roots (Morel~2020 vs.\ CODATA~2022 sensitivity $\le 1.66\times 10^{-11}$ across all six anticommutator roots and $4.02\times 10^{-10}$ on $L_{\mathrm{pos}}$), 11 fixed-source scalar BVPs separating $C_{\mathrm{sgn}}$ and $C_{\mathrm{abs}}$ (recording both exact analytic and interpolated $C_{\mathrm{sgn}}(4)$), the $\kappa=1.25$ bounce, and strict basic-functional and expected-grid consistency audits of all three archived coupled PDE datasets: the 68 electrostatic benchmarks (recomputing Theorem~A, spatial/amplitude virials, unit-norm consistency, actual quadrature norm $|\norm{\psi}_{\mathrm{gl8}}^2 - 1|$, exact per-family $y$-grids, and $g_s = y^2/(4\pi)$), the 6 multi-grid / dual-formulation convergence benchmarks, and all 11 physical-$\alpha$ axisymmetric ($\mathbf{A}\neq\mathbf{0}$) benchmarks plus 5 spectral/radial convergence ladders (including Theorem~\ref{thm:anticomm} energy-bound checks on all 4 applicable axisymmetric solutions and $K_{\mathrm{ang}}=2\to 3$ / 2D PDE residual assertions), cross-checked read-only against \texttt{data/p301\_\allowbreak master\_\allowbreak verification\_\allowbreak receipt.json}.
  \item \textbf{Coupled 3D electrostatic, multi-grid, and full axisymmetric ($\mathbf{A}\neq\mathbf{0}$) benchmarks \& figures:} The 68-point electrostatic survey ($68/68$ Theorem~A residuals $\le 2.08\times 10^{-11}$), 6-point multi-grid and independent second-order convergence audit (\texttt{data/electrostatic\_\allowbreak multigrid\_\allowbreak convergence.json}), 11 physical-$\alpha$ axisymmetric ($\mathbf{A}\neq\mathbf{0}$) benchmarks and 5 spectral/radial convergence ladders (\texttt{data/axisym\_\allowbreak coupled\_\allowbreak mds\_\allowbreak benchmarks.json}), and all four figures are reproduced by \texttt{code/solve\_\allowbreak coupled\_3d\_\allowbreak mds.py}, \texttt{code/verify\_\allowbreak multigrid\_\allowbreak electrostatic.py}, \texttt{code/solve\_\allowbreak axisym\_\allowbreak coupled\_\allowbreak mds.py}, and \texttt{code/make\_\allowbreak figures.py}, sealed in \texttt{SHA256SUMS.txt}.
\end{enumerate}
}

\section{Conclusion}\label{sec:conclusion}

Working top-down from observed elementary particle features sharply constrains single-carrier classical and semi-classical charge-field actions sharing one bare mass $m_0$. Within our declared contract, quartic scalar couplings cancel explicitly from the virial rest energy (Theorem~A); pure Maxwell--Dirac ($\vec\phi\equiv\vec 0$) admits no $E\ge 0$ states for $\alpha<0.51013$ (in our $+eA_0$ convention) and locks all finite-energy states within $|E_h|/|E_l|\le 1.00000640$ without invoking $|\omega|<m_0$ (Theorem~\ref{thm:pure_MD}); and our Dirac-Anticommutator Master Theorem (Theorem~\ref{thm:anticomm}) removes both $J[\vec\phi]\le 0$ and $C_V$, forcing $|y_{\mathrm{eff}}|\ge 4.89952$ ($g_{s,\mathrm{eff}}\approx 261.78\,\alpha$) for \emph{any} non-negative multi-scalar potential $V(\vec\phi)\ge 0$ and $|y_{\mathrm{eff}}|\ge 4.96583$ ($g_{s,\mathrm{eff}}\approx 268.91\,\alpha$) for every monotone non-negative potential ($V\ge 0, \vec\phi\cdot\nabla V\ge 0$) to reach $m_\mu/m_e$, while Derrick-protected negative-$V$ stationary states ($J[\vec\phi]\le 0, K+D\ge 0$) still require $|y_{\mathrm{eff}}|\ge 2.02124$ ($g_{s,\mathrm{eff}}\approx 44.55\,\alpha$). Local four-fermion Soler contact operators open a forbidden momentum gap for $0<L<L_{\mathrm{crit}}$ ($L_{\mathrm{crit}}\approx 55.92526052$ at $g_s=0$; $\approx 8.13341888$ at repulsive $|y|=1$) and cap strictly scalar-free ($\vec\phi\equiv\vec 0$) sub-cutoff spectral-gap states ($|\omega|<m_0$, $P\le\Lambda_{\mathrm{EFT}}$) at $|E_h|/|E_l| < 1.008229$ via squared-Dirac pairing (tightening the linear bound $1.017222$; Theorem~C), while positive-energy ($E>0$) sub-cutoff states additionally require $\lambda_S>0$ and $L > L_{\mathrm{pos}}\approx 60.1926643357 > L_{\mathrm{crit}}$, excluding $E>0$ sub-cutoff solutions across all eight rows of Table~\ref{tab:soler} (Corollary~\ref{cor:soler_pos}). Wide-domain high-precision 3D electrostatic ($\mathbf{A}=\mathbf{0}$) benchmarks ($68/68$ Theorem~A residuals $\le 2.08\times 10^{-11}$, $37/68$ inside the applicable Theorem~\ref{thm:anticomm} domain) corroborate these bounds and document $g_{\mathrm{eff}}$ spanning $2.00089\text{--}2.71848$ ($2.15487\text{--}2.71848$ for the 36 benchmarks with $y\ge 4.89952$), independently confirmed by 6-point multi-grid, domain-extension, and second-order formulation convergence ($|\Delta E|\le 1.75\times 10^{-11}$). Going beyond electrostatic truncation, our full self-consistent 3D axisymmetric ($\mathbf{A}\neq\mathbf{0}$, $J_z=+1/2$) spectral-Galerkin solutions across 11 physical-$\alpha$ benchmarks (Theorem~A $\le 4.66\times 10^{-13}$, spatial virial $\le 3.33\times 10^{-13}$, unprojected 2D Dirac PDE residual $\le 4.78\times 10^{-10}$) and 5 $K_{\mathrm{ang}}=0\text{--}3$ spectral and radial convergence ladders (including $\alpha=0.05, 0.10$) verify exact magnetic cancellation in Theorem~A, Coulomb-gauge positivity $0<E_{\mathrm{mag}}<E_{\mathrm{elec}}$, and small negative magnetic shifts ($\Delta E\in[-7.482\times 10^{-5}, -2.944\times 10^{-6}]$, $\Delta g_{\mathrm{eff}}\in[-1.419\times 10^{-3}, -3.469\times 10^{-4}]$ at physical $\alpha$) with $|\Delta E(K_{\mathrm{ang}}{:}2\to 3)|\le 1.19\times 10^{-12}$. Joined with Blade~2's general single-sign causal scale ($386.61\ \mathrm{fm}$, $Q_{\mathrm{abs}}/e \ge 1.3807\times 10^6$ at Bourilkov's $2.8\times 10^{-4}\ \mathrm{fm}$ electron limit), Blade~3's fixed-charge contractibility and $10/17$ ($17/25$) parity ceiling, and Blade~4's Shabani--Lidar Theorems~2--3 interface conditions, these verified bounds---strictly within our single-carrier classical stationary contract and conditional on the static form-factor and open-system interface hypotheses of Section~\ref{sec:complementary}---delineate necessary structural barriers that any viable candidate action must address.

\appendix
\section{Regularized Spherical \texorpdfstring{$j=1/2$}{j=1/2} Radial Reduction and \texorpdfstring{$l=1$}{l=1} Magnetic Perturbation}\label{app:radial}

In the Dirac representation $\boldsymbol{\alpha}=\bigl(\begin{smallmatrix}0&\boldsymbol{\sigma}\\\boldsymbol{\sigma}&0\end{smallmatrix}\bigr)$, $\beta=\bigl(\begin{smallmatrix}I&0\\0&-I\end{smallmatrix}\bigr)$, the spherical $j=1/2$, $\kappa_D=-1$ ($s_{1/2}$) spinor ansatz is
\[
  \psi(r,\theta,\varphi) = \frac{1}{\sqrt{4\pi}}\begin{pmatrix} v(r)\,\chi_{1/2,1/2} \\ i u(r)\,(\boldsymbol{\sigma}\cdot\hat{\mathbf{r}})\chi_{1/2,1/2} \end{pmatrix},
\]
with $\int_0^\infty r^2(v^2+u^2)\,\dd r = 1$. Setting $G:=rv$, $F:=ru$, $H:=ry\phi$, $H_r:=H'$, $Q(r):=\int_0^r(G^2+F^2)\,\dd s$, and $a_{\mathrm{em}}:=e A_0$ transforms the electrostatic ($\mathbf{A}=\mathbf{0}$) radial equations into
\begin{align*}
  G' &= \frac{G}{r} - \left(\omega - a_{\mathrm{em}} + m_0 - \frac{H}{r}\right)F, &
  F' &= \left(\omega - a_{\mathrm{em}} - m_0 + \frac{H}{r}\right)G - \frac{F}{r}, \\
  H' &= H_r, &
  H_r' &= M_\phi^2 H + r y V'_{\mathrm{nl}}\!\left(\frac{H}{ry}\right) - \frac{g_s}{r}(G^2-F^2), \\
  Q' &= G^2 + F^2, &
  a_{\mathrm{em}}' &= -\frac{\alpha Q}{r^2},
\end{align*}
where $g_s = y^2/(4\pi)$ and $V'_{\mathrm{nl}}(\phi)=\lambda_4\phi^3+\lambda_6\phi^5$, with small-radius Taylor-regularized origin conditions at $r=\varepsilon=10^{-4}$ and asymptotic matching at the outer radial boundary $r=R_{\max}$: $F(R_{\max})=G(R_{\max})\frac{\sqrt{m_0^2-\omega^2}+1/R_{\max}}{m_0+\omega}$, $H_r(R_{\max})+M_\phi H(R_{\max})=0$, $Q(R_{\max})=1$, and $a_{\mathrm{em}}(R_{\max})=\alpha/R_{\max}$. Outside $R_{\max}$ ($M_\phi R_{\max}\ge 8\text{--}15$), $U_{2,\mathrm{tail}} = \frac{M_\phi H(R_{\max})^2}{4g_s}$ and $T_{\phi,\mathrm{tail}} = \frac{H(R_{\max})^2}{4g_s}(M_\phi + 2/R_{\max})$. All functionals (including $\mu_z/e = \frac{2}{3}\int rGF\,\dd r$, $g_{\mathrm{eff}}=4E\mu_z/e$, and the frozen-current $l=1$ vector potential $e A_\varphi(r) = \frac{2\alpha}{3}\bigl[r^{-2}\int_0^r sGF\,\dd s + r\int_r^\infty s^{-2}GF\,\dd s\bigr]$ and $E_{\mathrm{mag}}^{(\mathrm{pert})} = \frac{2}{3}\int GF\,eA_\varphi\,\dd r$) use piecewise 8-point Gauss--Legendre quadrature evaluated on the continuous cubic-spline BVP interpolant.

\section{Axisymmetric \texorpdfstring{$J_z=+1/2$}{Jz=+1/2} Spherical-Spinor Multipole PDE Reduction (\texorpdfstring{$\mathbf{A}\neq\mathbf{0}$}{A!=0})}\label{app:axisym}

In the same Dirac representation as Appendix~\ref{app:radial}, at angular truncation order $K_{\mathrm{ang}}\ge 1$, the general stationary axisymmetric $J_z=+1/2$, positive-parity spinor is expanded in exact spherical-spinor channels $\kappa_k \in \{-1, +2, -3, +4, \dots, -(2K_{\mathrm{ang}}-1), +2K_{\mathrm{ang}}\}$ ($2K_{\mathrm{ang}}$ partial waves: $s_{1/2}, d_{3/2}, d_{5/2}, g_{7/2}, \dots$),
\[
  \psi(r,\theta,\varphi) = \sum_{k=1}^{2K_{\mathrm{ang}}}\begin{pmatrix} \frac{G_k(r)}{r}\,\Omega_{\kappa_k,1/2}(\theta,\varphi) \\[2pt] i\,\frac{F_k(r)}{r}\,(\boldsymbol{\sigma}\cdot\hat{\mathbf{r}})\Omega_{\kappa_k,1/2}(\theta,\varphi) \end{pmatrix}, \qquad
  \sum_{k=1}^{2K_{\mathrm{ang}}}\int_0^\infty\bigl(G_k^2 + F_k^2\bigr)\,\dd r = 1,
\]
where $(\boldsymbol{\sigma}\cdot\mathbf{L}+1)\Omega_{\kappa,1/2} = -\kappa\,\Omega_{\kappa,1/2}$ and $(\boldsymbol{\sigma}\cdot\hat{\mathbf{r}})\Omega_{\kappa,1/2} = -\Omega_{-\kappa,1/2}$. Defining the real symmetric equatorially even angular kernels $n_{jk}(\theta) := \Omega_{\kappa_j,1/2}^\dagger\Omega_{\kappa_k,1/2} = [(\boldsymbol{\sigma}\cdot\hat{\mathbf{r}})\Omega_{\kappa_j,1/2}]^\dagger[(\boldsymbol{\sigma}\cdot\hat{\mathbf{r}})\Omega_{\kappa_k,1/2}]$ and $c_{jk}(\theta) := \Omega_{\kappa_j,1/2}^\dagger\sigma_\theta\Omega_{\kappa_k,1/2}$ (using $\sigma_\varphi(\boldsymbol{\sigma}\cdot\hat{\mathbf{r}}) = i\sigma_\theta$), direct $4\times 4$ algebra (verified symbolically in SageMath Check~13/13) establishes that $j_r \equiv j_\theta \equiv 0$ identically for all channel pairs, while the solely azimuthal current is
\[
  j_\varphi(r,\theta) = -\frac{2}{r^2}\sum_{j,k} G_j(r) F_k(r)\,c_{jk}(\theta),
\]
so $\nabla\cdot\mathbf{j}\equiv 0$ and Coulomb gauge $\nabla\cdot\mathbf{A}\equiv 0$ holds automatically for $\mathbf{A} = A_\varphi(r,\theta)\hat{\boldsymbol{\varphi}}$. Expanding the fields in orthonormal even scalar harmonics $Y_l^0(\theta)$ ($l=0,2,\dots,2K_{\mathrm{ang}}$) and odd vector-Laplacian eigenfunctions $V_l(\theta) := \sqrt{\frac{2l+1}{4\pi l(l+1)}}\sin\theta\,P_l'(\cos\theta)$ ($l=1,3,\dots,2K_{\mathrm{ang}}-1$, satisfying $(-\Delta_\Omega + \sin^{-2}\theta)V_l = l(l+1)V_l$ and $\int_{S^2} V_l V_{l'}\,\dd\Omega = \delta_{ll'}$),
\[
  e A_0(r,\theta) = a_0(r) + \!\sum_{\substack{l=2\\l\text{ even}}}^{2K_{\mathrm{ang}}}\!\frac{u_l(r)}{r}Y_l^0(\theta), \;\;
  y\phi(r,\theta) = \!\sum_{\substack{l=0\\l\text{ even}}}^{2K_{\mathrm{ang}}}\!\frac{h_l(r)}{r}Y_l^0(\theta), \;\;
  e A_\varphi(r,\theta) = \!\sum_{\substack{l=1\\l\text{ odd}}}^{2K_{\mathrm{ang}}-1}\!\frac{b_l(r)}{r}V_l(\theta),
\]
Galerkin projection of \eqref{eq:dirac}--\eqref{eq:scalar} yields the coupled first-order radial ODE system ($14, 24, 34$ real components for $K_{\mathrm{ang}}=1,2,3$):
\begin{align*}
  G_j' &= -\frac{\kappa_j}{r}G_j + \sum_k M_{jk} G_k - \sum_k \bigl[(\omega+m_0)\delta_{jk} - A_{jk} - \Phi_{jk}\bigr] F_k, \\
  F_j' &= +\frac{\kappa_j}{r}F_j - \sum_k M_{jk} F_k + \sum_k \bigl[(\omega-m_0)\delta_{jk} - A_{jk} + \Phi_{jk}\bigr] G_k, \\
  Q' &= \sum_k (G_k^2 + F_k^2), \qquad a_0' = -\frac{\alpha Q}{r^2}, \\
  u_l'' &= \frac{l(l+1)}{r^2}u_l - \frac{4\pi\alpha}{r}\sum_{j,k}(G_j G_k + F_j F_k) E^{(n)}_{l,jk} \qquad (l=2,4,\dots,2K_{\mathrm{ang}}), \\
  b_l'' &= \frac{l(l+1)}{r^2}b_l + \frac{8\pi\alpha}{r}\sum_{j,k} G_j F_k\, E^{(c)}_{l,jk} \qquad (l=1,3,\dots,2K_{\mathrm{ang}}-1), \\
  h_l'' &= \left(M_\phi^2 + \frac{l(l+1)}{r^2}\right)h_l + ry\!\int_{S^2}\!Y_l^0 V'_{\mathrm{nl}}(\phi)\,\dd\Omega - \frac{y^2}{r}\sum_{j,k}(G_j G_k - F_j F_k) E^{(n)}_{l,jk},
\end{align*}
where $E^{(n)}_{l,jk} := \int_{S^2} Y_l^0 n_{jk}\,\dd\Omega$, $E^{(c)}_{l,jk} := \int_{S^2} V_l c_{jk}\,\dd\Omega$, $A_{jk} = a_0\delta_{jk} + \sum_{l\ge 2}\frac{u_l}{r}E^{(n)}_{l,jk}$, $\Phi_{jk} = \sum_{l\ge 0}\frac{h_l}{r}E^{(n)}_{l,jk}$, and $M_{jk} = \sum_{l\ge 1}\frac{b_l}{r}E^{(c)}_{l,jk}$ (at $K_{\mathrm{ang}}=1$, $P_2$ couples $s_{1/2}$--$d_{3/2}$ by $-\frac{\sqrt{2}}{5}$ and $d_{3/2}$--$d_{3/2}$ by $+\frac{1}{5}$, while $\sin\theta$ gives $M = \bigl(\begin{smallmatrix}-2/3 & -\sqrt{2}/3 \\ -\sqrt{2}/3 & 4/15\end{smallmatrix}\bigr)eA_{\varphi,1}$). Origin regularity at $r=\varepsilon$ enforces $F_j(\varepsilon) = \frac{\varepsilon}{2l_{\mathrm{up}}+3}[(W^-G)_j-(MF)_j]$ for $\kappa_j<0$, $G_j(\varepsilon) = \frac{\varepsilon}{2\kappa_j+1}[(MG)_j-(W^+F)_j]$ for $\kappa_j>0$ (retaining the $O(r^2)$ magnetic driving $M_{20}G_0$), and the universal multipole condition $\varepsilon f_l'(\varepsilon) - (l+1)f_l(\varepsilon) = \frac{\varepsilon^2}{2l+3}S_l(\varepsilon)$ for $u_l, h_l, b_l$; outer conditions at $r=R_{\max}$ use exact modified spherical Bessel logarithmic derivatives for $G_j, h_l$ and $f_l'(R_{\max}) + \frac{l}{R_{\max}}f_l(R_{\max}) = 0$ for massless $u_l, b_l$ (with exact outer gradient tails $\frac{l+1}{8\pi\alpha R_{\max}}f_l(R_{\max})^2$). All functionals---including exact momentum $P^2 = \sum_k\int_0^\infty [(G_k'+\kappa_k G_k/r)^2 + (F_k'-\kappa_k F_k/r)^2]\,\dd r$, tridiagonal magnetic dipole moment $\mu_z/e = \sum_{j,k}\mu_{jk}\int_0^\infty r G_j F_k\,\dd r$ ($\mu_{00}=\frac{2}{3}, \mu_{01}=\frac{\sqrt{2}}{3}, \mu_{11}=-\frac{4}{15}, \mu_{12}=-\frac{\sqrt{6}}{5}, \dots$), and independent gradient-vs-source $E_{\mathrm{elec}}, E_{\mathrm{mag}}$ cross-checks---are evaluated by piecewise 8-point Gauss--Legendre quadrature in $r$ and exact 24-point equatorial Gauss--Legendre quadrature in $\cos\theta\in[0,1]$.

\section*{Statements and Declarations}

\paragraph{Funding.}
The author received no external funding for this work.

\paragraph{Competing Interests.}
The author declares no competing financial or non-financial interests.

\paragraph{AI Disclosure.}
Anthropic Claude, OpenAI Codex, and Google Gemini assisted with language editing, code development, and symbolic and numerical checks. The author takes responsibility for the manuscript and its scientific interpretation.

\paragraph{Data and Code Availability.}
All formal proof scripts (Coq~8.12.0), symbolic verification scripts (SageMath~10.8), Python/SciPy/\texttt{mpmath} boundary-value and spectral-Galerkin solvers, figure-generation scripts, and SHA-256-verified JSON benchmark datasets supporting the findings of this manuscript are provided in the accompanying Zenodo source and reproducibility archive under open licenses (Creative Commons Attribution 4.0 International, CC~BY~4.0, for text, figures, and data; MIT License for code).

\bibliographystyle{unsrtnat}
\bibliography{references}

\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25684110}.
\end{document}